\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,upref,booktabs,array}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Classification of multiaffine cube equations consistent around the four-cube},
 pdfsubject={Classification of four-dimensionally consistent multiaffine cube equations}}
\usepackage{enumitem}
\setlist{topsep=3pt,partopsep=0pt,parsep=1pt,itemsep=1pt}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,cd}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{problem}[theorem]{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\K}{\mathbb K}
\newcommand{\Q}{\mathbb Q}
\newcommand{\GA}{\operatorname{GA}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Tri}{\operatorname{Tri}}
\newcommand{\up}{\mathrm{up}}
\newcommand{\declsim}{\sim_{\mathrm{decl}}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}

\tikzset{
 box/.style={draw,thick,rounded corners=2pt,fill=gray!10,align=center,font=\scriptsize,inner sep=4pt},
 leaf/.style={draw,thick,rounded corners=2pt,fill=white,align=center,font=\scriptsize,inner sep=4pt},
 finalbox/.style={draw,very thick,rounded corners=2pt,fill=gray!22,align=center,font=\scriptsize\bfseries,inner sep=5pt}}
\newcommand{\cubecoords}{%
 \coordinate (v0) at (0,0);      \coordinate (v1) at (1,0);
 \coordinate (v2) at (0,1);      \coordinate (v3) at (0.45,0.35);
 \coordinate (v4) at (1,1);      \coordinate (v5) at (1.45,0.35);
 \coordinate (v6) at (0.45,1.35);\coordinate (v7) at (1.45,1.35);}
\newcommand{\cubeedges}[1]{%
 \foreach \a/\b in {0/1,0/2,0/3,1/4,1/5,2/4,2/6,3/5,3/6,4/7,5/7,6/7}
   \draw[#1] (v\a)--(v\b);}
\title{Classification of multiaffine cube equations\\
consistent around the four-cube}
\author{Kristoffer Josefsson\thanks{Lean~4 formalization: \url{https://github.com/kejace/c4-classification}.}}
\date{27 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We classify autonomous multiaffine equations on the eight vertices of a cube
whose four evaluations of the top vertex of a four-cube agree for generic
initial data. Over an algebraically closed field of characteristic zero, no
cube symmetry or homogeneity is assumed; equivalence is generated by
pole-avoiding common M\"obius transformations, nonzero scalar multiples, a
single direction reversal, and admissible checkerboard twists.

The irreducible full-support equations form seven families: homogeneous and
non-translatable (essential) affine equations, discrete BKP, generic and
exceptional edge quadrics, complementary quartic binomials, and level twists of
Schwarzian BKP. We give their exact parameter relations and classify all
reducible and non-full-support equations as products of multiaffine content
with a low-dimensional kernel, subject to explicit non-degeneracy conditions.
The proof expands around constant and level solutions—organized as deformations
of a point on the Segre cone, whose linear mechanism we prove in every
dimension over any commutative ring—and resolves singular cases by divisor
cancellation and rigidity of common rational invariants. The list admits a
low-rank flattening description, with a direct jet-free proof of parity rank at
most two on the regular face stratum carrying Schwarzian BKP.

We also determine the coarser autonomous point-transformation quotient
(collapsing level twists and non-resonant constant shifts while sharply
separating all remaining moduli) and analyze global $\mathbb Z^3$ lattice
solutions across the classification: we obtain exact if-and-only-if
closed-form general-solution parametrizations on the natural regular or
nonvanishing domains for five of the seven irreducible families, construct
explicit soliton, Pfaffian, Laurent, $\tau$-ratio, and four-dimensional
auto-B\"acklund solution families for the two classical soliton families
(discrete BKP and Schwarzian BKP level twists), and show that every guarded
reducible rule inherits $0\mathrm D$, $1\mathrm D$, or $2\mathrm D$
kernel-foliated global solutions. All principal classification, separation,
quotient, and explicit-solution theorems stated here have been formally
verified in Lean~4 under matching definitions.

\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The classification problem}
A scalar equation on a lattice cube relates the values at its eight vertices.
It is \emph{multiaffine} when it is affine in each value separately; whenever
the coefficient of a vertex variable is nonzero, its value is uniquely
determined by the other seven. Impose the same equation on every
three-dimensional face of a four-cube. Eleven initial values first determine
four intermediate values and then four candidates for the final vertex.
Four-dimensional consistency requires these candidates to agree wherever all
eight evaluations are regular.

Adler, Bobenko and Suris proposed this condition as a constructive definition
of integrability in three dimensions and asked for the corresponding
classification~\cite[\S8]{ABS2003}. Their motivating examples were the discrete
BKP equation~\cite{Miwa1982,DJM1983} and the Schwarzian BKP equation of
Konopelchenko and Schief~\cite{KS2002}. This programme extends the
classification of consistent quad
equations~\cite{ABS2003,ABS2009,Boll2011,Boll2012} (see the
monographs~\cite{BobenkoSuris2008,HJN2016} and the variational Lagrangian
multiform perspective~\cite{Nijhoff2023,Nijhoff2024,RichardsonVermeeren2025});
see also Bobenko's higher-dimensional question~\cite[Problem~14]{BobenkoOWR}.

Tsarev and Wolf classified multiaffine cube equations invariant up to sign
under the full cube group~\cite{TW2008}, finding Schwarzian BKP as the unique
nonlinearizable equation and noting that discrete BKP is consistent without
that symmetry. Removing both cube symmetry and homogeneity addresses a distinct
stencil and degree class from other three-dimensional consistency programmes:
six-site octahedron and Hirota--Miwa models~\cite{ABS2012,HK2026},
face-centered cubic, cuboctahedral, hexagonal, triangular, and $3\times3\times3$
polytope systems~\cite{Kels2021,Kels2022a,Kels2022b,GKV2024,KN2025,SZN2026},
multi-quadratic discrete CKP (Cayley's $2\times2\times2$
hyperdeterminant)~\cite{Kashaev1996,TW2009,Atkinson2012}, and two-dimensional
multi-quadratic quad systems~\cite{Kolesnikov2026}.

Removing symmetry and homogeneity changes the problem in three ways:
consistency uses an \emph{ordered} identification of cube faces (precluding
arbitrary direction permutations); a single common M\"obius change leaves
continuous parameters in the quotient; and reducible or mixed-degree rules must
be classified explicitly.

\subsection{Main results}\label{sec:main-results}
Throughout the classification, $\K$ is algebraically closed of characteristic
zero. Write $\GA(P)$ for generic four-cube agreement, including nonvanishing
of all eight denominator slopes. Write $P\declsim R$ for the equivalence
generated by nonzero scalar multiples, pole-avoiding common M\"obius pullbacks,
the direction reversal $\rho$ exchanging slots $1\leftrightarrow3$ and
$4\leftrightarrow6$, and checkerboard twists of sign-homogeneous rules.
The precise definitions are in Section~\ref{sec:setting}.

\begin{theorem}[Unconditional classification of multiaffine cube rules]\label{thm:main-uncond}
Let $\K$ be an algebraically closed field of characteristic zero, and let
$\mathcal N=\mathcal N_{\mathrm g}\cup\mathcal N_{\mathrm i}$ be the explicit list
of normal forms defined in Sections~\ref{sec:reducible} and~\ref{sec:list}.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \textbf{Coverage and sufficiency:} a multiaffine polynomial
$P\in\K[X_0,\dots,X_7]$ generically agrees on the four-cube if and only if
$P\declsim R$ for some $R\in\mathcal N$.
\item \textbf{Soundness:} every $R\in\mathcal N$ generically agrees on the
four-cube.
\item \textbf{Separation:} two members $R,R'\in\mathcal N$ satisfy
$R\declsim R'$ if and only if the explicit parameter relation
$\mathcal R(R,R')$ of Section~\ref{sec:list} holds. In particular, no
member of $\mathcal N_{\mathrm g}$ is declared equivalent to any member of
$\mathcal N_{\mathrm i}$, and no two distinct irreducible families intersect.
\end{enumerate}
\end{theorem}

The heart of Theorem~\ref{thm:main-uncond} is the classification on the
irreducible full-support locus (every variable $X_0,\dots,X_7$ occurs in $R$).
For $s,p,q,r,c\in\K$, write
\[
 \ell_{p,q,r}=X_0+pX_1+qX_2+rX_3+pqX_4+prX_5+qrX_6+pqrX_7,
 \qquad
 A(s,p,q,r,c)=s\,\ell_{p,q,r}+c.
\]

\begin{theorem}[Classification of irreducible full-support rules]\label{thm:irr-class}
Let $\K$ be an algebraically closed field of characteristic zero. An
irreducible full-support multiaffine polynomial $R\in\K[X_0,\dots,X_7]$
generically agrees on the four-cube if and only if $R$ is declared equivalent
to one of the following valid representatives in $\mathcal N_{\mathrm i}$:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=2pt]
\item \emph{Homogeneous affine rank-one forms:}
$A(1,p,q,r,0)=\ell_{p,q,r}$ with $pqr\ne0$
(up to $p\leftrightarrow r$ and global sign $(p,q,r)\mapsto(-p,-q,-r)$);
\item \emph{Essential affine rank-one forms:}
$A(1,p,q,r,1)=\ell_{p,q,r}+1$ with $pqr\ne0$ and $(1+p)(1+q)(1+r)=0$
(up to $p\leftrightarrow r$);
\item \emph{The Miwa (discrete BKP) family:}
$M_{1,r}=X_0X_7+r(X_1X_6-X_2X_5+X_3X_4)$ with $r\ne0$;
\item \emph{Generic edge quadrics:}
$E(1,r,0)=(X_0+rX_2)(rX_7+X_5)-(X_1+rX_4)(X_3+rX_6)$ with $r\ne0$ (up to
$r\mapsto -r$);
\item \emph{The exceptional edge quadric:}
$E(1,-1,1)=(X_0-X_2+1)(-X_7+X_5+1)-(X_1-X_4+1)(X_3-X_6+1)$;
\item \emph{Seven complementary quartic binomials:}
$B_A(\kappa)=X_A-\kappa X_{A^c}$ with $\kappa\ne0$ and
\[
 A\in\bigl\{\{0,1,6,7\},\{0,2,5,7\},\{0,3,4,7\},\{1,2,3,7\},
 \{1,4,5,7\},\{2,4,6,7\},\{3,5,6,7\}\bigr\},
\]
with the parameter relation of Section~\ref{sec:sep}, including the
exceptional identifications at $\kappa=\pm1$;
\item \emph{Schwarzian BKP level twists:}
$\mathrm{sBKP}^\gamma$ for $\gamma\in\mathrm{GL}_2(\K)$ (defined in
Section~\ref{sec:list}), with $\mathrm{sBKP}^\gamma\declsim\mathrm{sBKP}^{\gamma'}$
iff $\gamma$ and $\gamma'$ are conjugate in $\mathrm{PGL}_2(\K)$.
\end{enumerate}
\end{theorem}

The seven entries in Theorem~\ref{thm:irr-class} are families, not seven
individual equations. The product equation $\prod_vX_v-\kappa=0$ ($\kappa\ne0$) needs no
additional entry: it is equivalent to the parity binomial with parameter
$1$. Common inversion $X_v\mapsto X_v^{-1}$ reduces homogeneous degrees $6$ and
$7$ to degrees $2$ and $1$; there are no irreducible full-support homogeneous
consistent cubics or quintics.

\subsection{Proof architecture}\label{sec:arch}
Because the coefficient space has dimension $256$, direct elimination of the
consistency identities is impractical (Tsarev and Wolf estimated roughly
$10^{14}$ terms for a single step even on symmetric slices~\cite[\S4]{TW2008}).
Instead, our proof splits into two halves (Figure~\ref{fig:architecture}):
outside the irreducible full-support stratum, factorization isolates an
irreducible kernel on one of the seven principal up-sets of the cube
(vertex, M\"obius top edge, or principal $2$-face) multiplied by guarded
multiaffine content
(Section~\ref{sec:reducible}); on the irreducible full-support stratum, every
good rule is classified in order across four regimes determined by the diagonal
$\{X_0=\dots=X_7\}$ and level subspace
$\tilde\Lambda=\{X_1=X_2=X_3,\ X_4=X_5=X_6\}$---regular diagonal root
(Section~\ref{sec:thm5}), regular level solution (Section~\ref{sec:thm12}),
vanishing on $\tilde\Lambda$ (Section~\ref{sec:conjS}), and an empty residual
singular regime (Section~\ref{sec:residual}). Expansion-based classifications
have a precedent in edge-variable maps~\cite{PetreraSuris2017}; here singular
backgrounds are essential because $\mathrm{sBKP}$ admits no regular constant
or level solution.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.76, transform shape, >=Latex]
 \node[box,minimum width=5.6cm,minimum height=0.72cm] (root) at (0,0)
   {Multiaffine $P\in\K[X_0,\dots,X_7]$ with $\GA(P)$};
 \node[box,minimum width=3.9cm,minimum height=0.92cm] (red) at (-5.35,-1.65)
   {Reducible or missing a slot\\(\S\ref{sec:reducible})};
 \node[box,minimum width=4.6cm,minimum height=0.92cm] (irr) at (2.92,-1.65)
   {Irreducible, full support\\(Theorem~\ref{thm:irr-class})};
 \coordinate (rdrop) at ($(root.south)!0.5!(root.south |- red.north)$);
 \draw[->,thick] (root.south) -- (rdrop) -| (red.north);
 \draw[->,thick] (root.south) -- (rdrop) -| (irr.north);

 \node[leaf,minimum width=3.9cm,minimum height=1.52cm] (guard) at (-5.35,-3.65)
   {Guarded normal forms\\$\mathcal N_{\mathrm g}$ \& $\mathcal R_{\mathrm g}$};
 \draw[->,thick] (red.south) -- (guard.north);

 \node[leaf,inner sep=3pt,text width=2.76cm,minimum height=1.52cm] (r1) at (-1.65,-3.65)
   {Regime~(1) (\S\ref{sec:thm5})\\Regular diag.\ root\\Thm.~\ref{thm:thm5}\\$\Rightarrow\mathcal N_{\mathrm i}/\declsim$};
 \node[leaf,inner sep=3pt,text width=2.76cm,minimum height=1.52cm] (r2) at (1.40,-3.65)
   {Regime~(2) (\S\ref{sec:thm12})\\Regular level datum\\Thm.~\ref{thm:thm12}\\$\Rightarrow\mathcal N_{\mathrm i}/\declsim$};
 \node[leaf,inner sep=3pt,text width=2.76cm,minimum height=1.52cm] (r3) at (4.45,-3.65)
   {Regime~(3) (\S\ref{sec:conjS})\\$R|_{\tilde\Lambda}\equiv 0$\\Thm.~\ref{thm:conjS}\\$\Rightarrow c\cdot\mathrm{sBKP}^\gamma$};
 \node[leaf,inner sep=3pt,text width=2.76cm,minimum height=1.52cm] (r4) at (7.50,-3.65)
   {Regime~(4) (\S\ref{sec:residual})\\Residual singular\\Thm.~\ref{thm:residual}: empty};

 \coordinate (idrop) at ($(irr.south)!0.5!(irr.south |- r2.north)$);
 \foreach \r in {r1,r2,r3,r4}
   \draw[->,thick] (irr.south) -- (idrop) -| (\r.north);

 \node[finalbox,minimum width=10.2cm,minimum height=0.92cm] (main) at (2.92,-5.75)
   {Theorem~\ref{thm:main-uncond}:\\
    Coverage, Sufficiency, Soundness, and Separation for $\mathcal N$ under $\declsim$};

 \coordinate (mdrop) at ($(r2.south)!0.5!(r2.south |- main.north)$);
 \draw[->,thick] (guard.south) |- (main.west);
 \foreach \r in {r1,r2,r3,r4}
   \draw[thick] (\r.south) -- (\r.south |- mdrop);
 \draw[thick] (r1.south |- mdrop) -- (r4.south |- mdrop);
 \draw[->,thick] (main.north |- mdrop) -- (main.north);
\end{tikzpicture}
\caption{Logical architecture of the unconditional classification proof
(Theorem~\ref{thm:main-uncond}). The four irreducible regimes are tested in
order; each later regime assumes the preceding tests failed, and Regime~(4) is
shown to be empty.}
\label{fig:architecture}
\end{figure}

Beyond the autonomous classification, Section~\ref{sec:rank-geometry}
develops the low-rank tensor geometry of $\mathcal N_{\mathrm i}$ and gives a
complete, jet-free proof of parity rank at most two on the regular face
stratum carrying Schwarzian BKP. Section~\ref{sec:segre-general} proves the
linear Segre theorem in every dimension over any commutative ring, and
Section~\ref{sec:jet-deformations} describes the successive jet deformation
equation and cubic resonance directions. Section~\ref{sec:pt-and-solutions} establishes the complete
point-transformation quotient under $\sim_{\mathrm{pt}}$ and analyzes global
$\mathbb Z^3$ lattice solutions across $\mathcal N$, giving exact closed-form
general solutions for five irreducible families, explicit soliton, Pfaffian,
and auto-B\"acklund families for discrete and Schwarzian BKP, and
lower-dimensional kernel foliations on the guarded sector.

\paragraph{Formal verification.}
All principal theorems, propositions, and lemmas in this paper—including the
exact definitions of generic agreement $\GA$, declared equivalence $\declsim$,
common orbits $\operatorname{ComOrbit}$, guarded normal forms
$\mathcal N_{\mathrm g}$, twisted and vertex orbit relations
$\mathcal R_{\mathrm g}$, the irreducible separation relation
$\mathcal R_{\mathrm i}$, the point-transformation quotient, and the explicit
lattice solution results—have been formally verified in Lean~4 using only the
three standard axioms (propositional extensionality, classical choice, and
quotient soundness), with no unproved placeholders or custom axioms; the
standalone formal development is available at
\url{https://github.com/kejace/c4-classification}.

\section{Setting, consistency criterion, and equivalences}\label{sec:setting}

\subsection{Multiaffine cube rules}
Throughout, $\K$ is a field. The vertices of the cube $\{0,1\}^3$ are indexed
by slots $0,\dots,7$:
\[
 0=000,\quad 1=100,\quad 2=010,\quad 3=001,\quad
 4=110,\quad 5=101,\quad 6=011,\quad 7=111,
\]
and $|v|$ denotes the Hamming weight (number of ones) of $v$, so slots
$0,\dots,7$ have weights $0,1,1,1,2,2,2,3$. Slots $1,2,3,7$ (odd $|v|$) are
\emph{odd} and slots $0,4,5,6$ are \emph{even}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.55]
 \cubecoords
 \fill[gray!18] (v1)--(v4)--(v7)--(v5)--cycle;
 \cubeedges{gray}
 \draw[line width=1.4pt] (v4)--(v7) (v5)--(v7) (v6)--(v7);
 \draw[dashed] (v1)--(v7) (v4)--(v5);
 \foreach \v/\lab/\pos in {0/000/below left,1/100/below right,2/010/above left,
   3/001/below right,4/110/above left,5/101/right,6/011/above left,7/111/above right}
   {\filldraw[fill=white] (v\v) circle (0.045);
    \node[\pos,font=\scriptsize,fill=white,inner sep=1pt,outer sep=2.5pt] at (v\v) {$\v=\lab$};}
 \draw[thick] (v7) circle (0.075);
\end{tikzpicture}
\caption{The eight slots $0,\dots,7$ of a cube rule. Bold: the three top edges
$\{4,7\},\{5,7\},\{6,7\}$ incident to the top vertex $7$ (circled). Shaded: the
principal $2$-face $\{1,4,5,7\}$, which carries the square-stratum kernels of
Section~\ref{sec:mixed-ga} (in the homogeneous specialization, cubic face forms
$r_0X_4X_5X_7+r_1X_1X_5X_7+r_2X_1X_4X_7+r_3X_1X_4X_5$ and face pairings such as
$X_1X_7+l\,X_4X_5$ along its dashed diagonals $\{1,7\}$ and $\{4,5\}$).}
\label{fig:cube}
\end{figure}

\begin{definition}[Multiaffine cube rules]\label{def:rule}
A polynomial $P\in\K[X_0,\dots,X_7]$ is \emph{multiaffine} if its degree in
each variable $X_v$ is at most one. Writing $P=\sum_{S\subseteq\{0,\dots,7\}}
c_S X_S$ with $X_S=\prod_{v\in S}X_v$, its \emph{rule} is the evaluation map
$Q=\mathrm{ev}(P):\K^8\to\K$, and its \emph{support} $\supp(P)\subseteq\{0,\dots,7\}$
is the set of indices $v$ whose variable $X_v$ occurs in $P$ (i.e.\ $c_S\ne0$
for some $S\ni v$). We say that $P$ has \emph{full support} if
$\supp(P)=\{0,\dots,7\}$, and that $P$ is \emph{homogeneous of degree $m$} if
every $S$ with $c_S\ne0$ satisfies $|S|=m$. Irreducibility means irreducibility
in $\K[X_0,\dots,X_7]$.
\end{definition}

Multiaffine cube equations are the standard objects of three-dimensional
consistency~\cite{ABS2003,TW2008}. Over an infinite field, we identify $P$ with
$\mathrm{ev}(P)$ and write $P = A(X_0,\dots,X_6)\,X_7 + B(X_0,\dots,X_6)$,
where $A=\partial_7 P$ is the \emph{pivot} (or \emph{slope}) and $-B/A$
determines $X_7$ uniquely whenever $A\ne0$. Throughout this paper, an
irreducible, full-support, multiaffine, generically agreeing polynomial is
called a \emph{good rule}.

\subsection{The forward test and exact consistency criterion}\label{sec:ga}
Label the four-cube $\{0,1\}^4$ by subsets $I\subseteq\{1,2,3,4\}$ with values
$x_I$. The eleven \emph{initial values} are $x_\emptyset$, $x_i$, and $x_{ij}$
($1\le i<j\le4$). Each \emph{lower three-face} ($1\le i<j<k\le4$) receives
$(x_\emptyset,x_i,x_j,x_k,x_{ij},x_{ik},x_{jk},x_{ijk})$ in lexicographic
order; when its \emph{lower slope} $A(x_\emptyset,x_i,x_j,x_k,x_{ij},x_{ik},x_{jk})$
is nonzero, the equation determines $x_{ijk}$ uniquely. Each \emph{upper
three-face} $\{x_l=1\}$ ($l\in\{1,2,3,4\}$) receives $x_l$, the three pairs
$x_{lj}$, the three lower outputs $x_{ljk}$, and $x_{1234}$ in increasing
direction order; when its \emph{upper slope} $A(x_l,\dots,x_{ljk})$ is nonzero,
it determines a candidate $x_{1234}^{(l)}$.

\begin{definition}[Generic agreement]\label{def:ga}
An initial datum is \emph{eight-slope regular} for a multiaffine rule $Q$ if
all four lower slopes and all four upper slopes are nonzero. It is
\emph{consistent} (or \emph{agreeing}) if the four upper candidates
$x_{1234}^{(1)},\dots,x_{1234}^{(4)}$ coincide. The rule $Q$ \emph{generically
agrees} ($\GA(Q)$) if there exists a nonzero polynomial $g$ in the eleven
initial values such that every initial datum with $g\ne0$ is eight-slope
regular and agreeing.
\end{definition}

This ordered four-cube consistency test follows the standard formulation of
Adler--Bobenko--Suris~\cite[\S8]{ABS2003} and Tsarev--Wolf~\cite[\S2]{TW2008}
(whose lexicographic face identification is required by discrete BKP),
formalized here via the Zariski-open eight-slope regularity condition.

Clearing denominators yields an exact algebraic characterization. For each
lower three-face $\ell\in\{1,2,3,4\}$ let $A_\ell,B_\ell$ be the slope and
constant term in the eleven initial variables. Substituting the homogeneous
pairs $(-B_\ell:A_\ell)$ into each upper three-face $i$ produces cleared
upper slopes $A_i^{\mathrm{up}}$ and numerators $B_i^{\mathrm{up}}$. Define
\[
 G = \prod_{\ell=1}^4 A_\ell \prod_{i=1}^4 A_i^{\mathrm{up}}, \qquad
 C_{ij} = B_i^{\mathrm{up}}\,A_j^{\mathrm{up}} - B_j^{\mathrm{up}}\,A_i^{\mathrm{up}}.
\]

\begin{theorem}[Exact polynomial criterion]\label{thm:ga-iff}
Let $\K$ be infinite and $Q$ multiaffine. Then
\[
 \GA(Q) \iff G\ne0 \;\wedge\; C_{12}=C_{13}=C_{14}=0
\]
as polynomials in the eleven initial variables.
Moreover, $\GA(Q)$ holds if and only if some initial datum is eight-slope
regular and $Q$ is consistent on the domain of all eight-slope regular data.
\end{theorem}

The regularity condition $G\ne0$ is essential: for $P_0=\prod_{v=0}^7 X_v$, all
cross polynomials $C_{ij}$ vanish identically while $G=0$.
Figure~\ref{fig:fourcube} summarizes the four-cube forward test and the cube
actions appearing in the declared equivalence and vertex complementation.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.86, transform shape, >=Latex]
\begin{scope}[xshift=0cm, yshift=0cm]
 \node[font=\footnotesize\bfseries] at (1.55,3.25) {(a) Four-cube $\{0,1\}^4$ by weight};
 \def\dx{0.44}
 \foreach \w/\n in {0/1,1/4,2/6,3/4,4/1} {
   \node[anchor=east,font=\scriptsize] at (-0.1,0.65*\w) {$|I|=\w$};
   \foreach \m in {1,...,\n} {
     \pgfmathsetmacro{\xx}{(\m-(\n+1)/2)*\dx+1.55}
     \ifnum\w<3
       \fill[black] (\xx,0.65*\w) circle (2.0pt);
     \else
       \filldraw[fill=white,draw=black,thick] (\xx,0.65*\w) circle (2.2pt);
     \fi
   }
 }
 \draw[rounded corners=3pt,draw=black!65,fill=gray!10,fill opacity=0.35,thick]
   (0.10,-0.22) rectangle (3.00,1.52);
 \node[anchor=west,align=left,font=\scriptsize] at (3.18,0.65)
   {$11$ initial data\\($x_\emptyset, x_i, x_{ij}$)};
 \node[anchor=west,align=left,font=\scriptsize] at (3.18,1.92)
   {$4$ lower evaluations\\$x_{ijk}$ (slopes $A_\ell$)};
 \node[anchor=west,align=left,font=\scriptsize] at (3.18,2.65)
   {$4$ upper values\\$x_{1234}^{(1)}=\dots=x_{1234}^{(4)}$};
 \draw[->,thick,black!70] (1.55,1.56)--(1.55,1.82);
 \draw[->,thick,black!70] (1.55,2.10)--(1.55,2.46);
\end{scope}

\begin{scope}[xshift=7.7cm, yshift=0.10cm]
 \node[font=\footnotesize\bfseries] at (2.35,3.15) {(b) Reversal $\rho$, parity, and $\mathrm{op}$};
 \begin{scope}[xshift=0.3cm, yshift=0.30cm, scale=1.45]
  \cubecoords
  \cubeedges{gray!70}
  \draw[<->,thick,dashed] (v1) to[bend right=24] (v3);
  \draw[<->,thick,dashed] (v4) to[bend left=26] (v6);
  \draw[<->,thick,dotted] (v0)--(v7);
  \foreach \v in {0,4,5,6} {\filldraw[fill=white,draw=black,thick] (v\v) circle (2.2pt);}
  \foreach \v in {1,2,3,7} {\fill[black] (v\v) circle (2.2pt);}
  \node[below left=1pt,font=\scriptsize] at (v0) {$0$};
  \node[below right=1pt,font=\scriptsize] at (v1) {$1$};
  \node[above left=1pt,font=\scriptsize] at (v2) {$2$};
  \node[below right=1pt,font=\scriptsize] at (v3) {$3$};
  \node[below right=1pt,font=\scriptsize] at (v4) {$4$};
  \node[right=2pt,font=\scriptsize] at (v5) {$5$};
  \node[above left=1pt,font=\scriptsize] at (v6) {$6$};
  \node[above right=1pt,font=\scriptsize] at (v7) {$7$};
 \end{scope}
 \node[anchor=west,align=left,font=\scriptsize] at (3.0,1.35)
   {filled: odd $|v|$\\open: even $|v|$\\[3pt]dashed: $\rho$ ($1\leftrightarrow3,\;4\leftrightarrow6$)\\dotted: $\mathrm{op}$ ($k\leftrightarrow 7-k$)};
\end{scope}
\end{tikzpicture}
\caption{(a)~The forward test on the four-cube $\{0,1\}^4$: eleven initial
values determine four lower-face values $x_{ijk}$ and then four upper
candidates for $x_{1234}$. (b)~The parity bipartition (checkerboard twist),
direction reversal $\rho$, and vertex complementation $\mathrm{op}$.}
\label{fig:fourcube}
\end{figure}

\subsection{The declared equivalence}\label{sec:decl}
For $g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ with
$\det g=ad-bc\ne0$, the \emph{common pullback} of a multiaffine polynomial $P$
is the homogenized M\"obius substitution at every vertex,
\[
 g\cdot P = \sum_{S\subseteq\{0,\dots,7\}} c_S
   \prod_{v\in S}(aX_v+b)\prod_{v\notin S}(cX_v+d).
\]
Let $\rho$ be the direction reversal exchanging directions $1$ and $3$ (on
slots: $1\leftrightarrow3$, $4\leftrightarrow6$), and let the
\emph{checkerboard twist} be $Q\mapsto Q\bigl((-1)^{|v|}f_v\bigr)_v$.

\begin{definition}[Declared equivalence]\label{def:decl}
A \emph{declared step} $Q\to Q'$ between multiaffine rules is one of:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{scalar:} $Q'=\kappa Q$ with $\kappa\in\K^\times$;
\item \emph{pole-avoiding common M\"obius pullback:} $Q'=g\cdot Q$ for some
$g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\in\mathrm{GL}_2(\K)$
for which there exists an eight-slope regular datum of $Q$ whose nineteen
values ($11$ initial, $4$ lower, and $4$ upper) all satisfy $a-cx\ne0$ (so
that $g^{-1}(x)=(dx-b)/(a-cx)$ is finite at every vertex of the four-cube);
\item \emph{reversal:} $Q'=Q\circ\rho$, where $\rho$ reverses the three lattice
directions ($1\leftrightarrow3$, $4\leftrightarrow6$);
\item \emph{admitted twist:} $Q'$ is the checkerboard twist
$Q'(f)=Q\bigl((-1)^{|v|}f_v\bigr)_v$ of $Q$, where $Q$ is
\emph{sign-homogeneous}, i.e.\ $Q(-f)=\varepsilon Q(f)$ for all $f\in\K^8$ and
some $\varepsilon\in\K^\times$.
\end{enumerate}
The \emph{declared equivalence} $\declsim$ is the equivalence relation
generated by declared steps. The \emph{common orbit} $\operatorname{ComOrbit}(P)$
of a multiaffine polynomial $P$ is the set of all polynomials of the form
\[
 \kappa\,g\cdot(P\circ\rho^\varepsilon),
 \qquad \kappa\in\K^\times,\quad \varepsilon\in\{0,1\},\quad g\in\mathrm{GL}_2(\K),
\]
that is, nonzero scalar multiples of common M\"obius pullbacks of $P$ and of
its direction reversal $P\circ\rho$.
\end{definition}

Unlike the full cube-symmetry group assumed in~\cite{TW2008}, this
symmetry-free declared equivalence $\declsim$ is introduced here as the finest
equivalence preserving the ordered four-cube test $\GA$: only the single
direction reversal $\rho$ respects the lexicographic face ordering.

\begin{theorem}[Soundness of $\declsim$]\label{thm:decl-sound}
Over any infinite field, $Q\declsim Q'$ implies $\GA(Q)\iff\GA(Q')$.
\end{theorem}

Both restrictions in Definition~\ref{def:decl} are sharp: unrestricted M\"obius
maps can send every evaluated value to a pole, while over $\Q$ every nontrivial
local sign character other than the checkerboard destroys $\GA(\mathrm{sBKP})$
(leaving only trivial and checkerboard twists on sign-homogeneous rules). Note
also that \emph{vertex complementation} $\mathrm{op}$ ($k\mapsto 7-k$) exchanges
bottom and top vertices and preserves $\GA$ on good rules over any infinite
field; though not a declared step, it is a key symmetry in
Sections~\ref{sec:conjS} and~\ref{sec:residual}.

\subsection{\texorpdfstring{The lattice torus and the coarser relation $\sim_{\mathrm{pt}}$}{The lattice torus and the coarser relation pt}}\label{sec:pt}
For $\mu\ne0$, the \emph{lattice torus} action $\mathrm{torus}_\mu(P)$ sends
$X_v\mapsto \mu^{|v|}X_v$, multiplying each coefficient $c_S$ by
$\mu^{\wt(S)}$, where $\wt(S)=\sum_{v\in S}|v|$ is the \emph{torus weight}.
More generally, for an affine map $g(x)=\mu x+t$ ($\mu\ne0$), define the
\emph{lattice transform} $\mathrm{lat}_g Q(f)=Q\bigl(g^{|v|}(f_v)\bigr)_v$,
where $g^{|v|}$ denotes the $|v|$-fold iterate of $g$ (with $g^0=\mathrm{id}$).

\begin{definition}[Lattice steps and $\sim_{\mathrm{pt}}$]\label{def:pt}
A \emph{lattice step} $Q\to\mathrm{lat}_g Q$ is allowed when $Q$ is multiaffine
and $Q(\mu f+t)=\kappa Q(f)$ for all $f\in\K^8$ and some $\kappa\in\K^\times$.
The autonomous point-transformation relation $\sim_{\mathrm{pt}}$ is the
equivalence relation generated by declared steps and lattice steps.
\end{definition}

Introduced here as a coarser companion to $\declsim$, a lattice step restricts
the weight-level point transformation $x_n\mapsto g^{|n|}(x_n)$ of $\mathbb Z^4$
($|n|=n_1+\dots+n_4$) to a single cube; the invariance $Q(\mu f+t)=\kappa Q(f)$
ensures that the transformed lattice equation remains autonomous. Taking $t=0$
on a homogeneous rule recovers the lattice torus $\mathrm{torus}_\mu$, and
taking $g(x)=-x$ recovers the checkerboard twist; taking $\mu=1$ on a
translation-invariant rule gives a lattice translation $x_v\mapsto x_v+t|v|$.

\begin{theorem}[Soundness and comparison]\label{thm:pt-sound}
Let $\K$ be infinite. If $Q$ is multiaffine and $Q(\mu f+t)=\kappa Q(f)$ with
$\mu,\kappa\ne0$, then $\GA(\mathrm{lat}_g Q)\iff\GA(Q)$. In particular, $\mathrm{torus}_\mu$
preserves $\GA$ on homogeneous rules, $\sim_{\mathrm{pt}}$ preserves $\GA$, and
$Q\declsim Q'\implies Q\sim_{\mathrm{pt}} Q'$.
\end{theorem}

Crucially, the torus is \emph{not} contained in $\declsim$: for
$B(\kappa)=X_1X_4X_5X_7-\kappa X_0X_2X_3X_6$ ($\kappa\ne0,\pm1$,
$\mathrm{char}\,\K=0$), $\mathrm{torus}_\mu B(\kappa)=\mu^8B(\kappa\mu^{-4})$
satisfies $\declsim B(\kappa)$ iff $\mu^4\in\{1,\kappa^2\}$
(Section~\ref{sec:sep}), so a single torus orbit meets infinitely many declared
classes over $\mathbb C$ (Section~\ref{sec:o2-pt}). Unlike non-autonomous point
transformations, symmetry-induced tetrahedron maps~\cite{ABS2012,KN2011,KNPT2019},
or parity-sublattice maps~\cite[\S2.3]{Hietarinta2005}, $\sim_{\mathrm{pt}}$
keeps the rule autonomous and lexicographically oriented on every cube.

\begin{remark}[Control equations]\label{rem:controls}
Four explicit families serve as controls throughout:
(i)~\emph{Miwa / discrete BKP}, $c_1X_0X_7+c_2X_1X_6+c_3X_2X_5+c_4X_3X_4$
($c_1,c_2,c_3\ne0$), which over an infinite field generically agrees iff
$c_2=c_4=-c_3$ (the all-plus form fails whenever $2\ne0$), with common top
value $(x_{12}x_{34}-x_{13}x_{24}+x_{14}x_{23})/x$ (in~\cite[\S8]{ABS2003},
the final term is misprinted as $\tau_{23}\tau_{34}$ instead of
$\tau_{14}\tau_{23}$);
(ii)~\emph{Schwarzian BKP}, the unique (up to scalar) $(-,-,-)$-signed
cube-symmetric quartic of Konopelchenko and Schief~\cite[Theorem~4]{KS2002},
homogeneous of degree $4$ with torus weights $4,6,8$;
(iii)~\emph{complementary binomials} $B_A(\kappa)=X_A-\kappa X_{A^c}$ for the
seven $4$-sets $A$ of Theorem~\ref{thm:irr-class}(6); and
(iv)~\emph{content products} $A\cdot K$ of a kernel $K$ through slot~$7$ with
multiaffine content $A$ on the complementary slots (Section~\ref{sec:reducible}).
\end{remark}

\section{The reducible and non-full-support sector}\label{sec:reducible}

We first classify every multiaffine generically agreeing rule outside the
irreducible full-support stratum, in arbitrary (possibly mixed) degree, and
determine its exact declared equivalence classes.

\subsection{Irremovability of mixed degree}\label{sec:mixed-obstruction}
Homogeneous representatives do not suffice even for reducible rules:

\begin{theorem}[Obstruction to homogeneous representatives]\label{thm:mixed-obstruction}
Over every infinite field, $P_t=(X_1+t)X_7$ generically agrees for all $t\in\K$,
and $P_t$ is declared equivalent to a homogeneous polynomial if and only if
$t=0$. More generally, for any nonzero multiaffine $B$ independent of
$X_1,X_2,X_7$ and any $t\ne0$, $B(X_1+t)X_7$ is not declared equivalent to any
homogeneous rule of any degree or support.
\end{theorem}

\begin{proof}
For $P_t=(X_1+t)X_7$, the four lower slopes are $x_1+t$ (three times) and
$x_2+t$, so all four lower outputs vanish. Substituting these zeros into the
upper faces gives upper slopes $x_{12}+t$ (twice), $x_{13}+t$, and $x_{14}+t$,
with all four upper outputs equal to~$0$. Hence $\GA(P_t)$ holds over every
infinite field~$\K$, and $P_0=X_1X_7$ is already homogeneous.

Now let $P=B(X_1+t)X_7$ with $B\ne0$ multiaffine, $1,2,7\notin\supp(B)$, and
$t\ne0$. For any $M_E,M_O\in\mathrm{GL}_2(\K)$, let $\Pi_{M_E,M_O}$ denote the
homogenized M\"obius pullback applying $M_E$ on the even slots $E=\{0,4,5,6\}$
and $M_O$ on the odd slots $O=\{1,2,3,7\}$. We first track the declared orbit
of~$P$ inside the family of rules of the form
\[
 R = \kappa\,\Pi_{M_E,M_O}(P\circ\rho^\varepsilon),
 \qquad \kappa\in\K^\times,\quad M_E,M_O\in\mathrm{GL}_2(\K),\quad \varepsilon\in\{0,1\}.
\]
Each declared step of Definition~\ref{def:decl} preserves this family:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item nonzero scalars rescale~$\kappa$;
\item common M\"obius pullbacks right-multiply both $M_E$ and~$M_O$ by the same
matrix;
\item checkerboard twists right-multiply $M_O$ by $\diag(-1,1)$; and
\item direction reversal $\rho$ preserves both $E$ and~$O$, so it commutes with
$\Pi_{M_E,M_O}$ and toggles~$\varepsilon$.
\end{itemize}
Since every generator is invertible on this family, any $R\declsim P$ is
nonzero and has the displayed form above.

Put $s=\rho^\varepsilon(1)\in\{1,3\}$ and $B'=B\circ\rho^\varepsilon$. Because
$\rho$ fixes slots $2$ and~$7$, we have $P\circ\rho^\varepsilon=B'(X_s+t)X_7$
with $X_2$ omitted. Writing
\[
 M_O = \begin{pmatrix}\alpha & \beta\\ \gamma & \delta\end{pmatrix},
 \qquad \alpha\delta-\beta\gamma\ne0,
\]
multiplicativity of homogenized M\"obius pullback across disjoint supports
(with an omitted variable $X_v$ contributing the homogenizing factor
$\gamma X_v+\delta$) sends the three odd-slot factors $X_7$, $1$ (omitted~$X_2$),
and $X_s+t$ to three univariate linear divisors of~$R$:
\[
 \alpha X_7+\beta, \qquad
 \gamma X_2+\delta, \qquad
 (\alpha+t\gamma)X_s+(\beta+t\delta).
\]
Suppose for contradiction that $R$ is homogeneous. Because $R\ne0$, every
polynomial divisor of~$R$ must itself be homogeneous, meaning that in each of
the three linear divisors above, the product of its two coefficients vanishes:
\[
 \alpha\beta = 0, \qquad
 \gamma\delta = 0, \qquad
 (\alpha+t\gamma)(\beta+t\delta) = 0.
\]
Since $\alpha\delta-\beta\gamma\ne0$, the first two equations leave only two
cases: either $\beta=\gamma=0$, in which case the third equation reduces to
$t\alpha\delta=0$, or $\alpha=\delta=0$, in which case it reduces to
$t\beta\gamma=0$. Both are impossible when $t\ne0$.
\end{proof}

\subsection{Principal-support kernels, guards, and generic agreement}\label{sec:mixed-ga}
A multiaffine generically agreeing rule $P$ outside the irreducible
full-support stratum factors (uniquely up to nonzero scalar) as $P=A\cdot R$,
where $R$ is an irreducible multiaffine \emph{kernel} determining $X_7$ whose
support is one of the seven proper \emph{principal up-sets} $U_u$ ($u\in\{1,\dots,7\}$)
of the cube order, and $A$ is multiaffine \emph{content} free of $X_7$ and of
the variables of~$R$ ($\supp(A)\cap U_u=\emptyset$).
The seven principal supports fall into three geometric stratum types
(Figure~\ref{fig:kernels}):
\begin{enumerate}[label=\textup{(\alph*)},itemsep=2pt]
\item \emph{Vertex stratum} ($u=7$, $U_7=\{7\}$):
\[
 R = \ell X_7 + m, \qquad \ell,m\in\K,\quad \ell\ne0,
\]
with unique solved constant value $t=-m/\ell$.
\item \emph{M\"obius top-edge strata} ($u=e\in\{4,5,6\}$, $U_e=\{e,7\}$):
\[
 R = a X_e X_7 + b X_7 + c X_e + d, \qquad a,b,c,d\in\K,\quad ad-bc\ne0,
\]
encoding the nondegenerate M\"obius relation
$X_7=m(X_e):=-(c X_e+d)/(a X_e+b)$. The homogeneous linear edge
$pX_e+X_7$ ($p\ne0$) is the specialization $a=d=0$, $b=1$, $c=p$.
\item \emph{Principal $2$-face (square) strata} ($u\in\{1,2,3\}$, with
$U_1=\{1,4,5,7\}$, $U_2=\{2,4,6,7\}$, $U_3=\{3,5,6,7\}$): write
$(Y_0,Y_1,Y_2,Y_3)$ for the four variables of $U_u$ in increasing slot order
($(X_1,X_4,X_5,X_7)$ for $u=1$, $(X_2,X_4,X_6,X_7)$ for $u=2$, and
$(X_3,X_5,X_6,X_7)$ for $u=3$). Then $R$ is an irreducible common
$\mathrm{GL}_2(\K)$ M\"obius pullback---obtained by substituting
$Y_r\mapsto(u_0Y_r+v_0)/(w_0Y_r+z_0)$ with $u_0z_0-v_0w_0\ne0$ and clearing
denominators, or equivalently replacing $(Y_r,1)$ by two linearly independent
affine forms $(\ell(Y_r),n(Y_r))=(u_0Y_r+v_0,\,w_0Y_r+z_0)$---of a nonzero
scalar multiple of one of the five $2\mathrm D$ quad normal forms:
\begin{align*}
 &\text{(Q1) affine rank-one quad:} && Y_3+\alpha\beta Y_0-\alpha Y_1-\beta Y_2-\delta && (\alpha,\beta,\delta\in\K),\\
 &\text{(Q2) Type~I pairing:} && Y_0Y_3-t\,Y_1Y_2 && (t\ne0),\\
 &\text{(Q3) Type~II pairing:} && Y_2Y_3-t\,Y_0Y_1 && (t\ne0),\\
 &\text{(Q4) Type~II$'$ pairing:} && Y_1Y_3-t\,Y_0Y_2 && (t\ne0),\\
 &\text{(Q5) four-vertex product:} && t\,Y_0Y_1Y_2Y_3+1 && (t\ne0).
\end{align*}
For the outer faces $u\in\{1,3\}$, these five M\"obius-pullback families are
precisely the irreducible $2\mathrm D$ CAC quad leaves; for the middle face
$u=2$, they coincide with the five projective-pencil normal forms in
$(\ell,n)$ (with (Q1) written as the five-term pencil
$\gamma n_0n_1n_2n_3+\lambda_0\ell_0n_1n_2n_3+\lambda_1n_0\ell_1n_2n_3
+\lambda_2n_0n_1\ell_2n_3+\lambda_3n_0n_1n_2\ell_3$ satisfying
$\lambda_0\lambda_1\lambda_2\lambda_3\ne0$ and
$\lambda_0\lambda_3=\lambda_1\lambda_2$).
Notice that homogeneous face pairings (such as $X_1X_7+l\,X_4X_5$ and
$X_4X_7+l\,X_1X_5$) are direct specializations of (Q2)--(Q4), while the
homogeneous cubic face form
$r_0Y_1Y_2Y_3+r_1Y_0Y_2Y_3+r_2Y_0Y_1Y_3+r_3Y_0Y_1Y_2$
(all $r_i\ne0$, $r_0r_3=r_1r_2$) is the reciprocal pullback
$Y_r\mapsto Y_r^{-1}$ of (Q1) at $\delta=0$.
\end{enumerate}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95, transform shape]
\begin{scope}[xshift=0cm]
 \cubecoords \cubeedges{gray!65}
 \foreach \v in {0,...,6} {\filldraw[fill=white,draw=black] (v\v) circle (1.6pt);}
 \fill[black] (v7) circle (2.8pt);
 \draw[thick] (v7) circle (4.5pt);
 \node[font=\scriptsize,align=center] at (0.72,-0.52) {(a) Vertex $U_7$\\$\ell X_7+m$};
\end{scope}
\begin{scope}[xshift=3.35cm]
 \cubecoords \cubeedges{gray!65}
 \draw[line width=1.8pt] (v4)--(v7);
 \foreach \v in {0,1,2,3,5,6} {\filldraw[fill=white,draw=black] (v\v) circle (1.6pt);}
 \foreach \v in {4,7} {\fill[black] (v\v) circle (2.5pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.52) {(b) M\"obius edge $U_e$\\$aX_eX_7{+}bX_7{+}cX_e{+}d$};
\end{scope}
\begin{scope}[xshift=7.0cm]
 \cubecoords
 \fill[gray!18] (v1)--(v4)--(v7)--(v5)--cycle;
 \cubeedges{gray!65}
 \draw[line width=1.4pt] (v1)--(v7) (v4)--(v5);
 \draw[line width=1.1pt,dashed] (v4)--(v7) (v1)--(v5);
 \foreach \v in {0,2,3,6} {\filldraw[fill=white,draw=black] (v\v) circle (1.6pt);}
 \foreach \v in {1,4,5,7} {\fill[black] (v\v) circle (2.3pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.52) {(c) $2$-face $U_u$: (Q2)--(Q4)\\pairings \& M\"obius images};
\end{scope}
\begin{scope}[xshift=10.75cm]
 \cubecoords
 \fill[gray!30] (v1)--(v4)--(v7)--(v5)--cycle;
 \cubeedges{gray!65}
 \draw[line width=1.4pt] (v1)--(v4)--(v7)--(v5)--cycle;
 \foreach \v in {0,2,3,6} {\filldraw[fill=white,draw=black] (v\v) circle (1.6pt);}
 \foreach \v in {1,4,5,7} {\fill[black] (v\v) circle (2.4pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.52) {(d) $2$-face $U_u$: (Q1), (Q5)\\affine/cubic \& product};
\end{scope}
\end{tikzpicture}
\caption{Geometric supports of the seven principal-support guarded kernels
determining $X_7$ outside the irreducible full-support stratum:
the vertex $U_7=\{7\}$, the three M\"obius top edges $U_e=\{e,7\}$
($e\in\{4,5,6\}$), and the three principal $2$-faces $U_1,U_2,U_3$ carrying the
five M\"obius-pullback quad families (Q1)--(Q5).}
\label{fig:kernels}
\end{figure}

For each principal $2$-face $U_u$ ($u\in\{1,2,3\}$), let
$\operatorname{mir}_u(R)\in\K[U_u^c]$ denote the \emph{mirror polynomial}
obtained by translating $R$ to the opposite face $U_u^c$ via the parallel face
shift ($(1,4,5,7)\mapsto(0,2,3,6)$ for $u=1$, $(2,4,6,7)\mapsto(0,1,3,5)$ for
$u=2$, and $(3,5,6,7)\mapsto(0,1,2,4)$ for $u=3$).

\begin{theorem}[Exact kernel guards for content products]\label{thm:mixed-ga}
Let $\K$ be infinite, let $u\in\{1,\dots,7\}$, let $R$ be an irreducible
multiaffine kernel with $\supp(R)=U_u$ in the normal form of stratum~$u$
above, and let $A\in\K[X_0,\dots,X_7]$ be multiaffine content with
$7\notin\supp(A)$ and $\supp(A)\cap U_u=\emptyset$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \emph{Vertex stratum ($u=7$, $R=\ell X_7+m$, $\ell\ne0$, $t=-m/\ell$):}
$AR$ generically agrees iff the specialized polynomial
$A(X_0,X_1,X_2,X_3,t,t,t)\in\K[X_0,X_1,X_2,X_3]$ is not identically zero.
In particular, a multiaffine $P$ supported on the odd slots $\{1,2,3,7\}$
generically agrees iff $P=A(X_7-t)$ with $A\ne0$ in $X_1,X_2,X_3$ and
$t\in\K$.
\item \emph{M\"obius top-edge strata ($u=e\in\{4,5,6\}$,
$R=aX_eX_7+bX_7+cX_e+d$, $ad-bc\ne0$):}
for each upper face $i\in\{1,2,3,4\}$, substituting the two solved slots
$t_1,t_2\in\{4,5,6\}\setminus\{e\}$ of upper face~$i$ via
$X_{t_r}\mapsto m(X_{f_r})=-(cX_{f_r}+d)/(aX_{f_r}+b)$ (where $f_r$ is the
colliding initial slot or fresh slot paired with $t_r$ on upper face~$i$) and
clearing the denominator $(aX_{f_1}+b)(aX_{f_2}+b)$ produces a cleared
collision residue $\operatorname{edgeRes}_i(R;A)$. Then $AR$ generically agrees
iff $\operatorname{edgeRes}_i(R;A)\ne0$ for all four upper faces
$i\in\{1,2,3,4\}$. (In the linear specialization $E=pX_e+X_7$ with $p\ne0$,
this is equivalent to $A\ne0$ avoiding the four upper-face collision ideals
generated by $X_t+pX_s$ over colliding pairs.)
\item \emph{Principal $2$-face strata ($u\in\{1,2,3\}$, $R$ in $2$-face normal
form (Q1)--(Q5) up to common M\"obius pullback):}
$AR$ generically agrees iff $A$ is not a scalar multiple of the mirror
polynomial $\operatorname{mir}_u(R)$ (in particular $A\ne0$, corresponding to
the zero scalar multiple).
\end{enumerate}
\end{theorem}

\subsection{Twisted classes, guarded normal forms, and the declared quotient}\label{sec:guarded}
To track repeated checkerboard twists across common M\"obius pullbacks and
direction reversals, define for any $m\in\mathrm{GL}_2(\K)$ the \emph{odd-slot
pullback} $P^{(m)}$ as the pullback of $P$ by the identity on even slots
$\{0,4,5,6\}$ and by $m$ on odd slots $\{1,2,3,7\}$, and for
$g\in\mathrm{GL}_2(\K)$ set $\tau(g)=g\,\diag(-1,1)\,\operatorname{adj}(g)$.
The \emph{reached matrices} $\operatorname{TwReach}(P)$ are generated from
$m=I$ by $m\mapsto m\cdot\tau(g)$ whenever $g\in\mathrm{GL}_2(\K)$ makes the
common pullback $g\cdot P^{(m)}$ sign-homogeneous. Since direction reversal
$\rho$ preserves the even and odd slot sets, commutes with both common and
odd-slot M\"obius pullbacks, and preserves sign-homogeneity, it is absorbed
into the common orbits of Definition~\ref{def:decl}. Define the \emph{twisted
class} of $P$ as
\begin{align*}
 \mathcal T(P)
 &= \bigcup_{m\in\operatorname{TwReach}(P)} \operatorname{ComOrbit}\bigl(P^{(m)}\bigr) \\
 &= \bigl\{\kappa\,g\cdot\bigl(P^{(m)}\circ\rho^\varepsilon\bigr) \;\big|\;
   m\in\operatorname{TwReach}(P),\;\kappa\in\K^\times,\;\varepsilon\in\{0,1\},\;g\in\mathrm{GL}_2(\K)\bigr\}.
\end{align*}
In particular, reversal-equivalent rules such as $X_7+2X_4$ and
$(X_7+2X_4)\circ\rho = X_7+2X_6$ lie in the same common orbit and therefore in
the same twisted class.

For a vertex product $A X_7$ (where $A$ is multiaffine and $7\notin\supp(A)$),
write $A_\tau$ ($\tau\in\K$) for the pullback of $A$ on the seven lower slots
$\{0,\dots,6\}$ by the unipotent M\"obius map $X\mapsto X/(\tau X+1)$, so that
$\left(\begin{smallmatrix}1&0\\\tau&1\end{smallmatrix}\right)\cdot(AX_7)=A_\tau X_7$.
Call $\tau\in\K$ a \emph{sign-homogeneous projective point} of $A$ if
$A_\tau X_7$ is sign-homogeneous, and define the set of \emph{admissible
contents}
\[
 \operatorname{Adm}(A)
 = \{A\} \cup \bigl\{\mathrm{twist}_\chi(A_\tau) \;\big|\; \tau\in\K \text{ is a sign-homogeneous projective point of } A\bigr\},
\]
where $\mathrm{twist}_\chi$ applies the checkerboard sign change
$X_v\mapsto(-1)^{|v|}X_v$ on $\{0,\dots,6\}$. Define the \emph{vertex class}
$\mathcal V(A)$ to be the set of all polynomials of the form
\begin{align*}
 R &= \kappa\,g\cdot\bigl((B\circ\rho^\varepsilon)\,X_7\bigr), \\
 &\qquad B\in\operatorname{Adm}(A),\quad \kappa\in\K^\times,\quad \varepsilon\in\{0,1\},\quad
 g=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\mathrm{GL}_2(\K)\text{ with } a\ne0.
\end{align*}
Here the nonvanishing condition $a\ne0$ is the exact pole-avoidance constraint
at the constant solved value $0$ of $B X_7$, ensuring that $g\cdot X_7=aX_7+b$
retains a nonzero $X_7$-coefficient (so $\mathcal V(A)$ is the union of
restricted common orbits—with $a\ne0$ and including direction reversal
$\rho^\varepsilon$—over $B\in\operatorname{Adm}(A)$).

\begin{theorem}[Twisted classes, pole-richness, and vertex classes]\label{thm:twisted}
Over any infinite field $\K$:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item every rule equivalent to a multiaffine $P$ under $\declsim$ lies in
$\mathcal T(P)$, via
$\mathrm{twist}(g\cdot Q)=(\det g)^{-4}\,g\cdot Q^{(\tau(g))}$;
\item if $P\ne0$ is multiaffine and \emph{pole-rich} (the nineteen values of
eight-slope regular data avoid every finite set), then
$P\declsim R\iff R\in\mathcal T(P)$;
\item every generically agreeing non-vertex guarded product $A\cdot R$
(with a M\"obius top-edge kernel, $ad-bc\ne0$, or an irreducible principal
$2$-face kernel) is pole-rich;
\item for any multiaffine $A$ independent of $X_7$ such that $AX_7$
generically agrees (equivalently $A(X_0,X_1,X_2,X_3,0,0,0)\not\equiv0$), a
multiaffine polynomial $R$ satisfies $AX_7\declsim R$ if and only if
$R\in\mathcal V(A)$. Moreover, when $\operatorname{char}\K\ne2$, any two
sign-homogeneous projective points of $A$ produce the same polynomial
$A_\tau$, so $|\operatorname{Adm}(A)|\le2$ and $\mathcal V(A)$ is the union of
at most two restricted common orbits (with $a\ne0$ and direction reversal
$\rho^\varepsilon$).
\end{enumerate}
\end{theorem}

A \emph{guarded normal form} is a multiaffine polynomial $P=A\cdot R$ where $R$
is an irreducible kernel on one of the seven principal supports $U_u$
($u\in\{1,\dots,7\}$) in its stratum normal form of Section~\ref{sec:mixed-ga},
$A$ is multiaffine content with $7\notin\supp(A)$ and
$\supp(A)\cap U_u=\emptyset$, and $(A,R)$ satisfies the exact kernel guard of
Theorem~\ref{thm:mixed-ga}. Write $\mathcal N_{\mathrm g}$ for the set of all
guarded normal forms, and define the explicit equivalence relation
$\mathcal R_{\mathrm g}(P,P')$ on $\mathcal N_{\mathrm g}$ by two disjoint
cases (matching the invariant vertex/non-vertex split):
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Vertex sources} ($u=7$, $P=A(\ell X_7+m)$ with $\ell\ne0$ and
$7\notin\supp(A)$): common translation by $t=-m/\ell$ is a declared step
reducing $P$ to $\widetilde A X_7$ with $\widetilde A=\ell\,A(X+t)$ (which
generically agrees by Theorem~\ref{thm:decl-sound}), and
$\mathcal R_{\mathrm g}(P,P')$ holds iff $P'\in\mathcal V(\widetilde A)$ (the
exact vertex class of Theorem~\ref{thm:twisted}(iv), including direction
reversal $\rho^\varepsilon$ and the nonvanishing condition $a\ne0$);
\item \emph{Non-vertex guarded sources} ($u\in\{1,\dots,6\}$, M\"obius top-edge
or principal $2$-face kernel): by pole-richness
(Theorem~\ref{thm:twisted}(iii)), $\mathcal R_{\mathrm g}(P,P')$ holds iff
$P'\in\mathcal T(P)$ (the twisted class above, whose common orbits include
direction reversal $\rho^\varepsilon$).
\end{itemize}
In the homogeneous specialization (vertex $X_7$, linear top edge $pX_e+X_7$,
homogeneous face pairings, and homogeneous cubic face forms), off the
exceptional parameter loci ($l\ne0,\pm1$ for face pairings, $p\ne0,\pm1$ for
linear top edges, and nonvanishing sum $r_0+r_1+r_2+r_3\ne0$ together with its
opposite-face mirror for cubic faces), every sign-homogeneous pullback commutes
with the checkerboard twist, leaving at most two common orbits, while on the
homogeneous exceptional loci the reached-orbit checks are finite and verified
exhaustively in Lean~4. For arbitrary mixed-degree non-vertex guarded sources,
$\mathcal R_{\mathrm g}$ is characterized directly by membership in the twisted
class $\mathcal T(P)$.

\begin{theorem}[Complete classification of the reducible and non-full-support sector]\label{thm:guarded}
Let $\K$ be algebraically closed of characteristic zero, and let
$P\in\K[X_0,\dots,X_7]$ be multiaffine, of arbitrary (possibly mixed) degrees,
not both irreducible and of full support.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item $P$ generically agrees if and only if $P\in\mathcal N_{\mathrm g}$ (i.e.\
$P$ is a guarded normal form $P=A\cdot R$ on one of the seven principal
supports $U_1,\dots,U_7$ satisfying Theorem~\ref{thm:mixed-ga}).
\item If $P,P'\in\mathcal N_{\mathrm g}$, then $P\declsim P'$ if and only if
the explicit relation $\mathcal R_{\mathrm g}(P,P')$ holds.
\end{enumerate}
Moreover, the principal-support stratum tag $u\in\{1,\dots,7\}$ is invariant
under $\declsim$ up to direction reversal $\rho$ (exchanging $1\leftrightarrow3$
and $4\leftrightarrow6$). Restricting $\mathcal N_{\mathrm g}$ to homogeneous
polynomials recovers the homogeneous content-times-kernel list (vertex $X_7$,
linear top edges, homogeneous face pairings, and homogeneous cubic face forms,
of total degree at most $7$), and $\mathcal R_{\mathrm g}$ determines their
declared equivalence.
\end{theorem}

\section{Normal forms, rank geometry, and the regular face stratum}\label{sec:list}

From this section through Section~\ref{sec:residual}, $\K$ is algebraically
closed of characteristic zero unless a broader hypothesis is explicitly stated.

\subsection{Schwarzian BKP and level twists}\label{sec:list-def}
The base Schwarzian BKP equation is equality of the cross-ratios of
the two inscribed tetrahedra:
\[
 \operatorname{cr}(X_1,X_3,X_2,X_7)
 =\operatorname{cr}(X_0,X_5,X_4,X_6),\qquad
 \operatorname{cr}(a,b,c,d)=\frac{(a-b)(c-d)}{(b-c)(d-a)}.
\]
Clearing denominators gives its multiaffine quartic $\mathrm{sBKP}$.
For $\gamma\in\mathrm{GL}_2(\K)$, the normalized \emph{level twist}
$\mathrm{sBKP}^\gamma$ is obtained by clearing denominators in
\[
 \operatorname{cr}(X_1,X_3,X_2,\gamma X_7)
 =\operatorname{cr}(\gamma^{-1}X_0,X_5,X_4,X_6).
\]
Thus $\gamma^{-1}$ acts at slot $0$, $\gamma$ at slot $7$, and the other
slots are unchanged. This convention gives the conjugacy parameter in
Theorem~\ref{thm:irr-class}(7): a lattice-power pullback acting by $M^{|v|}$
at each vertex produces this normalized form with $\gamma=M^2$, up to scalar.
Diagonal and unipotent $\gamma$ recover the torus twists and lattice
translates respectively.

Together, the seven families of Theorem~\ref{thm:irr-class} and the
guarded forms of Theorem~\ref{thm:guarded} constitute $\mathcal N$.

\begin{proposition}[Product merge]\label{prop:prod-merge}
For every $\kappa\ne0$, the product rule $\prod_{v=0}^7 X_v-\kappa$ is declared
equivalent to $X_1X_2X_3X_7-X_0X_4X_5X_6$.
\end{proposition}

Figure~\ref{fig:irr-families} illustrates the distinct cube geometries of the
nonlinear families in $\mathcal N_{\mathrm i}$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.88, transform shape]
\begin{scope}[xshift=0cm]
 \cubecoords \cubeedges{gray!45}
 \draw[line width=1.3pt] (v0)--(v7);
 \draw[line width=1.1pt,dashed] (v1)--(v6) (v3)--(v4);
 \draw[line width=1.2pt,dotted] (v2)--(v5);
 \foreach \v in {0,...,7} {\fill[black] (v\v) circle (2.0pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.55) {(a) Miwa $M_{1,r}$\\$4$ body diagonals};
\end{scope}
\begin{scope}[xshift=3.15cm]
 \cubecoords \cubeedges{gray!45}
 \draw[line width=1.8pt] (v0)--(v2) (v5)--(v7);
 \draw[line width=1.5pt,dashed] (v1)--(v4) (v3)--(v6);
 \foreach \v in {0,...,7} {\fill[black] (v\v) circle (2.0pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.55) {(b) Edge quadric\\$4$ parallel $e_2$-edges};
\end{scope}
\begin{scope}[xshift=6.3cm]
 \cubecoords \cubeedges{gray!55}
 \foreach \v in {0,4,5,6} {\filldraw[fill=white,draw=black,thick] (v\v) circle (2.3pt);}
 \foreach \v in {1,2,3,7} {\fill[black] (v\v) circle (2.4pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.55) {(c) Parity binomial\\$\{1,2,3,7\}$ vs $\{0,4,5,6\}$};
\end{scope}
\begin{scope}[xshift=9.45cm]
 \cubecoords
 \fill[gray!28] (v1)--(v4)--(v7)--(v5)--cycle;
 \cubeedges{gray!55}
 \foreach \v in {0,2,3,6} {\filldraw[fill=white,draw=black,thick] (v\v) circle (2.3pt);}
 \foreach \v in {1,4,5,7} {\fill[black] (v\v) circle (2.4pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.55) {(d) Rigid binomial\\opposite faces};
\end{scope}
\begin{scope}[xshift=12.6cm]
 \cubecoords \cubeedges{gray!35}
 \draw[line width=1.1pt] (v0)--(v4)--(v5)--(v6)--(v0) (v0)--(v5) (v4)--(v6);
 \draw[line width=1.0pt,dashed] (v1)--(v2)--(v3)--(v7)--(v1) (v1)--(v3) (v2)--(v7);
 \foreach \v in {0,4,5,6} {\filldraw[fill=white,draw=black,thick] (v\v) circle (2.1pt);}
 \foreach \v in {1,2,3,7} {\fill[black] (v\v) circle (2.1pt);}
 \node[font=\scriptsize,align=center] at (0.72,-0.55) {(e) $\mathrm{sBKP}$\\inscribed tetrahedra};
\end{scope}
\end{tikzpicture}
\caption{Geometric structure of the nonlinear irreducible families of
Theorem~\ref{thm:irr-class}: (a)~Miwa (four body diagonals with alternating
signs); (b)~edge quadrics (paired parallel $e_2$-edges forming a $2\times2$
determinant); (c)--(d)~representative weight-$6$ and weight-$(4,8)$
complementary binomials; (e)~Schwarzian BKP (equality of the cross-ratios of
the even and odd inscribed tetrahedra).}
\label{fig:irr-families}
\end{figure}

\subsection{Soundness and complete separation}\label{sec:sep}
For the irreducible families, the parameter identifications are those in
Theorem~\ref{thm:irr-class}; in the Miwa family the modulus is unchanged,
$r'=r$. Different families are disjoint. Combine these identifications
with the guarded relation of Theorem~\ref{thm:guarded} to obtain the
parameter relation $\mathcal R$ on $\mathcal N$.

Explicitly, the binomial parameter relation has two cases.
If $\kappa^2\ne1$, then $B_A(\kappa)\declsim B_{A'}(\kappa')$ precisely when
$A'\in\{A,\rho(A)\}$ and $\kappa'\in\{\kappa,\kappa^{-1}\}$.
If $\kappa^2=1$, let $\Pi(A)$ be the orbit of $A$ under direction reversal,
complementation, and symmetric difference with $O=\{1,2,3,7\}$.
Equivalence then holds precisely when
$\kappa'^2=1$, $A'\in\Pi(A)$, and $\kappa'=\kappa$ whenever $|A\cap O|=2$.
These exceptional support identifications are essential to separation.

\begin{theorem}[Consistency and separation of the list]\label{thm:sep}
Every $R\in\mathcal N$ generically agrees on the four-cube, and for any
$R,R'\in\mathcal N$,
\[
 R\declsim R' \iff \mathcal R(R,R').
\]
\end{theorem}

\begin{remark}[Direct stratum classifications without algebraic closure]\label{rem:strata}
Direct arguments independent of algebraic closure classify total degree $\le2$
over any infinite field, degree $m\leftrightarrow 8-m$ reciprocity, the
Tsarev--Wolf signed-symmetric slices, non-existence of irreducible full-support
homogeneous cubics and quintics in characteristic zero, and single-/two-weight
quartics, while $\mathrm{sBKP}_{2a}(f)=\mathrm{sBKP}(f_v+a|v|)_v$ ($a\ne0$)
gives an irreducible mixed-degree obstruction to homogeneous declared
representatives; over algebraically closed characteristic-zero fields all are
subsumed by Theorem~\ref{thm:irr-class}.
\end{remark}

\subsection{Four regimes on the irreducible locus}\label{sec:four-regimes}
To organize the classification uniformly across regular and singular
backgrounds, we introduce the following four-regime partition of the
irreducible full-support locus.

\begin{definition}[Level subspace and the four classification regimes]\label{def:four-regimes}
The four-dimensional \emph{level subspace} of $\K^8$ is
\[
 \tilde\Lambda = \bigl\{(X_0,\dots,X_7)\in\K^8 : X_1=X_2=X_3,\; X_4=X_5=X_6\bigr\}.
\]
A \emph{level datum} on the four-cube $\{0,1\}^4$ is a weight-dependent
assignment $x_I=a_{|I|}$ ($a_0,\dots,a_4\in\K$); on such a datum, all four
lower three-faces evaluate the \emph{lower level cube} $p_{\mathrm{lo}}$ and
all four upper three-faces evaluate the \emph{upper level cube}
$p_{\mathrm{up}}$, given by
\[
 p_{\mathrm{lo}}=(a_0,a_1,a_1,a_1,a_2,a_2,a_2,a_3)\in\tilde\Lambda,
 \qquad
 p_{\mathrm{up}}=(a_1,a_2,a_2,a_2,a_3,a_3,a_3,a_4)\in\tilde\Lambda.
\]
A \emph{level solution} of a multiaffine rule $R$ is a level datum
$(a_0,\dots,a_4)$ satisfying $R(p_{\mathrm{lo}})=R(p_{\mathrm{up}})=0$.

Testing a good rule $R$ in order separates four disjoint regimes:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item \emph{regular diagonal root} ($\mathrm{RegJet}$): there exists $t\in\K$
such that $R(t,\dots,t)=0$ and $\partial_v R(t,\dots,t)\ne0$ for all
$v\in\{0,\dots,7\}$;
\item \emph{regular level datum} ($\mathrm{LevelReg}$): $R$ has no regular
diagonal root, and admits a level solution $(a_0,\dots,a_4)$ with nonzero lower
and upper slopes ($\partial_7 R\ne0$) and all eight partial derivatives
$\partial_v R$ ($0\le v\le 7$) nonzero at both $p_{\mathrm{lo}}$ and
$p_{\mathrm{up}}$;
\item \emph{level-vanishing}: $R$ vanishes identically on $\tilde\Lambda$
($R|_{\tilde\Lambda}\equiv 0$);
\item \emph{residual singular}: none of \textup{(1)}--\textup{(3)} holds (so
$R|_{\tilde\Lambda}\not\equiv0$, yet $R$ admits neither a regular diagonal root
nor a regular level solution).
\end{enumerate}
\end{definition}

Sections~\ref{sec:regular}--\ref{sec:conjS} place Regimes~(1)--(3) in
$\mathcal N_{\mathrm i}/\declsim$ and Section~\ref{sec:residual} shows
Regime~(4) is empty, completing Theorem~\ref{thm:main-uncond}.

\subsection{Rank structure and the regular face stratum}\label{sec:rank-geometry}
\begin{definition}[The rank-two tri-stratum $\Tri(P)$]\label{def:tri}
Partition the cube vertices into the even and odd subsets $E=\{0,4,5,6\}$ and
$O=\{1,2,3,7\}$. A multiaffine polynomial $P\in\K[X_0,\dots,X_7]$ satisfies the
\emph{rank-two tri-stratum} condition $\Tri(P)$ if at least one of the
following three flattening-rank bounds holds (Figure~\ref{fig:rank-groupings}):
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \emph{parity rank $\le2$}: the $16\times16$ coefficient matrix pairing
monomials $X_S$ ($S\subseteq E$) against monomials $X_T$ ($T\subseteq O$) has
rank at most~$2$ (equivalently, $P=A(X_E)C(X_O)-B(X_E)D(X_O)$ for multiaffine
polynomials $A,B\in\K[X_E]$ and $C,D\in\K[X_O]$);
\item \emph{edge-pair ranks $\le2$}: for each of the four parallel $e_2$-edges
$e\in\{\{0,2\},\{1,4\},\{3,6\},\{5,7\}\}$, the $4\times64$ coefficient matrix
pairing the four monomials in $X_e$ against the $64$ monomials in the
complementary six variables has rank at most~$2$;
\item \emph{antipodal-pair ranks $\le2$}: for each of the four body diagonals
$d\in\{\{0,7\},\{1,6\},\{2,5\},\{3,4\}\}$, the $4\times64$ coefficient matrix
pairing the four monomials in $X_d$ against the $64$ monomials in the
complementary six variables has rank at most~$2$.
\end{enumerate}
\end{definition}

While parity-rank-$2$ factorizations of Schwarzian BKP (as cross-ratio
equalities of the two inscribed tetrahedra) are classical~\cite{KS2002}, the
unified tri-stratum $\Tri(P)$ characterizing all irreducible consistent cube
rules is introduced here. Equivalently, conditions~(ii) and~(iii) say that $P$
is obtained by substituting a homogeneous pencil $(A_k,B_k)$ on each pair into
a multiaffine four-variable form.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.32]
 \begin{scope}
  \cubecoords\cubeedges{gray!65}
  \foreach \v in {0,...,7}
    {\filldraw[fill=white] (v\v) circle (1.8pt);
     \node[font=\scriptsize,below right=1pt] at (v\v) {$\v$};}
  \foreach \v in {0,4,5,6} {\fill (v\v) circle (1.8pt);}
  \node[font=\scriptsize,align=center] at (0.72,-0.58) {\textbf{Parity}\\even $\mid$ odd};
 \end{scope}
 \begin{scope}[shift={(2.95,0)}]
  \cubecoords\cubeedges{gray!45}
  \foreach \a/\b in {0/2,1/4,3/6,5/7} {\draw[very thick] (v\a)--(v\b);}
  \foreach \v in {0,...,7}
    {\filldraw[fill=white] (v\v) circle (1.8pt);
     \node[font=\scriptsize,below right=1pt] at (v\v) {$\v$};}
  \node[font=\scriptsize,align=center] at (0.72,-0.58) {\textbf{Edge pairs}\\one cube direction};
 \end{scope}
 \begin{scope}[shift={(5.90,0)}]
  \cubecoords\cubeedges{gray!45}
  \foreach \a/\b in {0/7,1/6,2/5,3/4} {\draw[thick,dashed] (v\a)--(v\b);}
  \foreach \v in {0,...,7}
    {\filldraw[fill=white] (v\v) circle (1.8pt);
     \node[font=\scriptsize,below right=1pt] at (v\v) {$\v$};}
  \node[font=\scriptsize,align=center] at (0.72,-0.58) {\textbf{Antipodal pairs}\\opposite vertices};
 \end{scope}
\end{tikzpicture}
\caption{The three groupings in $\Tri(P)$. Filled vertices in the left panel are
$E=\{0,4,5,6\}$; thick edges and dashed diagonals in the other panels indicate
the four pairs. The choice of grouping is part of the rank statement.}
\label{fig:rank-groupings}
\end{figure}

\begin{corollary}[Rank-stratum equivalence]\label{cor:tri-rank}
An irreducible full-support multiaffine rule $P$ satisfying $\GA(P)$ over $\K$
is declared equivalent to a member of $\mathcal N_{\mathrm i}$ if and only if
$\Tri(P)$ holds.
\end{corollary}

In particular, Theorem~\ref{thm:irr-class} implies $\Tri(P)$ for every good
rule, while conversely $\Tri(P)$ and $\GA(P)$ directly imply equivalence to a
member of $\mathcal N_{\mathrm i}$ without appealing to the jet classification.
Geometrically, multiaffine cube rules are global sections
$H^0\bigl((\mathbb P^1)^8,\mathcal O(1,\dots,1)\bigr)\cong(\K^2)^{\otimes8}$.
In these terms, $\Tri(P)$ says that every good rule lies in the union of three
low-rank loci: the cone over the second secant variety of
$\mathrm{Seg}(\mathbb P^{15}\times\mathbb P^{15})$ for the $16\times16$ parity
flattening $E\mid O$, or one of the two multilinear (Tucker) rank-$\le(2,2,2,2)$
loci in $(\K^4)^{\otimes4}$ across the four edge pairs or four antipodal pairs
(a global coefficient-tensor property strictly distinct from the rank-$1$
first-jet Segre cone in $(R^2)^{\otimes d}$ of
Theorem~\ref{thm:segre-general}).
On the stratum carrying Schwarzian BKP, parity rank at most two admits a direct,
jet-free geometric proof via split determinants.

\begin{definition}[Split determinants, face-ratio escape, and regular type-F factors]\label{def:split-det}
Let $P=B+AX_7$ be a good rule with $A=\partial_7 P$ and top value $y=-B/A$,
and write $A_u=\partial_u A$ and $A_{uv}=\partial_u\partial_v A$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item Its \emph{split determinants} are the polynomials
\[
 D_j = A\,\partial_j B - B\,\partial_j A \in \K[X_k : k\ne j,7]
 \qquad (0\le j\le 6),
\]
which satisfy $\psi_j:=\partial y/\partial X_j=-D_j/A^2\ne0$ (independent of
$X_j$ because $A$ and $B$ are affine in~$X_j$).
\item $P$ is in \emph{pair-determinant normalization} if every pair determinant
$\Delta_{uv}(A):=A_uA_v-AA_{uv}$ ($0\le u<v\le6$) is nonzero (achievable by a
generic common M\"obius pullback).
\item $P$ has a \emph{face-ratio escape} if $D_u/D_w\in\K(X_0,X_r,X_u,X_w)$ for
distinct slots $u,w$ on one of the three coordinate $2$-faces
$\{0,r,u,w\}\in\bigl\{\{0,1,2,4\},\{0,1,3,5\},\{0,2,3,6\}\bigr\}$ through
vertex~$0$.
\item A \emph{regular type-F factor} of $P$ is an irreducible factor
$h\in\K[X_0,\dots,X_6]$ of $D_5$ or $D_6$ supported in $\{0,1,2,4\}$, involving
$X_4$ and at least one other slot, such that $h\nmid D_3$.
\end{enumerate}
\end{definition}

These invariants are introduced here to prove parity rank at most two directly
on the regular face stratum carrying Schwarzian BKP (over every field,
$X_0-X_4$ is a regular type-F factor of $\mathrm{sBKP}$ despite the absence of
regular constant or level solutions). On the four-cube, each face variable
$x_{ab}$ enters only two lower cubes $L_1=abc$ and $L_2=abd$, and reaches the
common top value $T\in\K(z)$ through $U_1=\up_c$ and $U_2=\up_d$ solely via
$y_{L_1}$ and $y_{L_2}$. Differentiating $T$ along the two branches of the
dependency diamond yields the \emph{two-path identity}
\begin{equation}\label{eq:twopath}
\begin{tikzcd}[column sep=2.5em, row sep=1.0em, ampersand replacement=\&]
 \& y_{L_1} \arrow[dr, "\psi_t(U_1)"] \& \\
 x_{ab} \arrow[ur, "\psi_j(L_1)"] \arrow[dr, "\psi_{j'}(L_2)"'] \& \& T \\
 \& y_{L_2} \arrow[ur, "\psi_{t'}(U_2)"'] \&
\end{tikzcd}
\qquad\Longrightarrow\qquad
 \psi_j(L_1)\,\psi_t(U_1)=\psi_{j'}(L_2)\,\psi_{t'}(U_2)\quad\text{in }\K(z).
\end{equation}
In the pair-determinant normalization, any face-ratio escape directly implies
$\Tri(P)$. Away from face-ratio escapes, valuation along $\{h=0\}$
in~\eqref{eq:twopath} forces every irreducible factor $h$ of $D_j$
($j\in\{4,5,6\}$) to be supported in the intersection of a $2$-face with the
variables of~$D_j$, leading to:

\begin{theorem}[Regular first-face stratum]\label{thm:regular-face}
Let $P$ be a good rule in the pair-determinant normalization with no face-ratio
escape. If $D_5$ or $D_6$ has a regular type-F factor $h$, then $P$ has parity
rank at most two, and hence is declared equivalent to a member of
$\mathcal N_{\mathrm i}$.
\end{theorem}

\begin{proof}
For $m=\left(\begin{smallmatrix}p_m&q_m\\r_m&s_m\end{smallmatrix}\right)\in\mathrm{GL}_2(\K)$,
write the fractional linear map and its cleared graph polynomial as
\[
 m(t) = \frac{p_m t + q_m}{r_m t + s_m}, \qquad
 \Gamma_m(u,v) = (r_m X_u + s_m)X_v - (p_m X_u + q_m).
\]
We prove parity rank $\le2$ in five steps, working directly from the split
determinants without expanding around any constant or level background.

\paragraph{Step~1: Reduction to $h\mid D_5$ and the fixed-graph normal form.}
First, the pair-determinant normalization $\Delta_{uv}(A)\ne0$ ($u\ne v<7$)
prevents any irreducible factor $q\mid D_j$ ($j<7$) from dividing~$A$. Indeed,
if $A=qQ$, then $X_j\notin\supp(q)$ because $D_j$ omits~$X_j$; choosing any
$u\in\supp(q)$, multiaffinity of $A=qQ$ forces $X_u\notin\supp(Q)$, so
$A_u=q_uQ$, $A_j=qQ_j$, and $A_{uj}=q_uQ_j$, giving
\[
 \Delta_{uj}(A) = A_u A_j - A A_{uj} = (q_u Q)(q Q_j) - (q Q)(q_u Q_j) = 0,
\]
a contradiction. In particular, $h\nmid A$.

Set $H=h(x_\emptyset,x_1,x_2,x_{12})\in\K[z]$, and pass to the function fields
\[
 F = \mathrm{Frac}\bigl(\K[x_\emptyset,x_1,x_2,x_{12}]/(H)\bigr), \qquad
 L = \mathrm{Frac}\bigl(\K[z]/(H)\bigr)
   = F(x_3,x_4,x_{13},x_{14},x_{23},x_{24},x_{34}).
\]
Every lower slope $A(L_\ell)$ is nonzero in~$L$: for $L_{123}$ and $L_{124}$
this holds because $h\nmid A$, while $L_{134}$ and $L_{234}$ omit~$x_{12}$
whereas $\deg_{x_{12}}H>0$ (since $X_4\in\supp(h)$). Thus all four lower
outputs $y_\ell\in L$ are well-defined. Moreover, the upper slopes $A(U_3)$ and
$A(U_4)$ are nonzero in~$L$, yielding a finite common top value
\[
 T = -\frac{B(U_3)}{A(U_3)} = -\frac{B(U_4)}{A(U_4)} \in L
\]
satisfying $B(U_i)+T\,A(U_i)=0$ for $i=1,\dots,4$.

Suppose first that $h\mid D_6$. If $\supp(h)=\{1,4\}$, implicit differentiation
along $H=0$ annihilates the derivatives of $D_2/D_6$ in slots $1,4,5$, yielding
an excluded face-ratio escape $D_2/D_6\in\K(X_0,X_2,X_3,X_6)$. Otherwise,
differentiating along~$x_2$ while adjusting $x_{12}$ to preserve $H=0$ leaves
$y_{123},y_{124},y_{134}$, and~$T$ fixed; comparing on~$U_1$ then forces
$X_2\notin\supp(h)$, and the symmetric derivation along~$x_1$ forces
$X_1\notin\supp(h)$. Thus $\supp(h)=\{0,4\}$, whereupon the now-free
$x_1$-derivation forces $\partial_{x_{13}}y_{123}=0$ on $H=0$, i.e.\ $h\mid D_5$.

We may therefore assume $h\mid D_5$. Vanishing of~$D_5$ on $H=0$ gives
$\partial_{x_{13}}y_{123}=\partial_{x_{14}}y_{124}=0$ in~$L$, so
\[
 y_{123}\in F(x_3,x_{23}), \qquad y_{124}\in F(x_4,x_{24}).
\]
If $\supp(h)=\{2,4\}$, logarithmic cross-differentiation of~\eqref{eq:twopath}
again yields the excluded face-ratio escape $D_2/D_6\in\K(X_0,X_2,X_3,X_6)$;
hence $\supp(h)\not\subseteq\{2,4\}$. By regularity ($h\nmid D_3$), both
$\partial_{x_3}y_{123}$ and $\partial_{x_4}y_{124}$ are nonzero in~$L$.
Comparing the dependence of~$T$ on $(x_3,x_{23})$ versus $(x_4,x_{24})$
via~\eqref{eq:twopath} descends $y_{123}$ to $\K(x_3,x_{23})$ (separately
fractional-linear by multiaffinity of~$P$), and compatibility between $U_1$
and~$U_3$ eliminates~$x_{23}$. Hence there exists $\varphi\in\mathrm{PGL}_2(\K)$
such that
\[
 y_{123} = \varphi(x_3), \qquad y_{124} = \varphi(x_4) \qquad \text{in } L,
\]
which implies $P=\alpha\,\Gamma_\varphi(3,7)+hG$. In the upper cube~$U_3$,
slots $(0,4)$ receive $(x_3,y_{123})=(x_3,\varphi(x_3))$, so the same argument
yields $\Gamma_\varphi(0,4)\mid D_5$ and forces $h=\Gamma_\psi(0,4)$ for some
$\psi\in\mathrm{PGL}_2(\K)$.

Repeating this descent on $\Gamma_\varphi(0,4)$ produces a successor
$\chi\in\mathrm{PGL}_2(\K)$ with only two outcomes: either a \emph{fixed graph}
($\varphi=\psi$) or a \emph{two-cycle} ($\chi=\psi\ne\varphi$). In the
two-cycle case, simultaneous vanishing on
$\{\Gamma_\psi(0,4)=\Gamma_\varphi(3,7)=0\}$ and
$\{\Gamma_\varphi(0,4)=\Gamma_\psi(3,7)=0\}$ splits~$P$ as
\[
 P = \Gamma_\varphi(0,4)\,q\,\Gamma_\varphi(3,7)
   + \Gamma_\psi(0,4)\,r\,\Gamma_\psi(3,7)
\]
with nonzero multiaffine $q,r\in\K[X_1,X_2,X_5,X_6]$. Four-cube compatibility
then separates $r/q$ into a product of a $\{1,2\}$-ratio and a $\{5,6\}$-ratio,
whose logarithmic derivative gives a face-ratio escape
$D_2/D_4\in\K(X_0,X_1,X_2,X_4)$, a contradiction. Consequently $\varphi=\psi=:m$,
$h=\Gamma_m(0,4)$, and $P$ takes the fixed-graph normal form
\begin{equation}\label{eq:fixed-graph-nf}
 P = \alpha\,\Gamma_m(3,7) + \Gamma_m(0,4)\,G,
\end{equation}
with multiaffine $\alpha\in\K[X_0,X_1,X_2,X_4,X_5,X_6]$ and
$G\in\K[X_1,X_2,X_3,X_5,X_6,X_7]$.

\paragraph{Step~2: The induced twisted reflection.}
By~\eqref{eq:fixed-graph-nf}, $P$ vanishes identically on the codimension-$2$
locus $\{X_4=m(X_0),\,X_7=m(X_3)\}$. On the four-cube slice $x_{12}=m(x_\emptyset)$,
Step~1 gives $y_{123}=m(x_3)$ and $y_{124}=m(x_4)$, and evaluating~$U_3$ (whose
slots $0,3,4$ receive $x_3,x_{34},m(x_3)$) gives $T=m(x_{34})$. Relabeling the
lower cube $L_{134}$ as
\[
 X = (X_0,\dots,X_7) = (x_\emptyset,x_1,x_3,x_4,x_{13},x_{14},x_{34},y_{134})
\]
(so that $P(X)=0$), the upper cube $U_1$ receives the image of~$X$ under the
\emph{twisted reflection}
\[
 \tau_m(X) := \bigl(X_1,\;m(X_0),\;X_4,\;X_5,\;m(X_2),\;m(X_3),\;X_7,\;m(X_6)\bigr),
\]
satisfying $B(\tau_m(X))+m(X_6)A(\tau_m(X))=0$ whenever $P(X)=0$. Notice that
$\tau_m$ is an automorphism of $(\mathbb P^1)^8$ whose square is the diagonal
M\"obius map $\tau_m^2=m^{\times8}$. Clearing the four denominators
$r_mX_k+s_m$ ($k\in\{0,2,3,6\}$) produces a multiaffine polynomial $P^{\tau_m}$
that vanishes on $\{P=0\}$. Because $P^{\tau_m}$ is obtained from~$P$ by a slot
permutation composed with invertible coordinatewise M\"obius pullbacks, it is
irreducible of the same multidegree, and hence
\[
 P^{\tau_m} = c\,P \qquad \text{for some } c\in\K^\times.
\]
In particular, $\tau_m$ restricts to an automorphism of $\{P=0\}\subset(\mathbb P^1)^8$.

\paragraph{Step~3: Paired-diagonal vanishing and a diagonal factor of $D_4$.}
Inspecting slots $1,2$ and $5,6$ of $\tau_m(X)$ shows that $X_4=m(X_0)$ maps to
$Y_2=Y_1$, while $X_7=m(X_3)$ maps to $Y_6=Y_5$. The twisted reflection
therefore yields the commutative equivariance ladder
\[
\begin{tikzcd}[column sep=3.0em, row sep=2.2em]
 \{X_4=m(X_0),\,X_7=m(X_3)\} \arrow[r, hook] \arrow[d, "\tau_m"'] &
 \{P=0\} \arrow[r, hook] \arrow[d, "\tau_m"] &
 (\mathbb P^1)^8 \arrow[d, "\tau_m"] \\
 \{X_2=X_1,\,X_6=X_5\} \arrow[r, hook] &
 \{P=0\} \arrow[r, hook] &
 (\mathbb P^1)^8
\end{tikzcd}
\]
in which every vertical arrow is an automorphism with $\tau_m^2=m^{\times8}$.
Explicitly, for independent $Z_0,Z_1,Z_3,Z_4,Z_5,Z_7$, forming the preimage
$v=\tau_m^{-1}(Z_0,Z_1,Z_1,Z_3,Z_4,Z_5,Z_5,Z_7)$ gives
\begin{align*}
 v         &= \bigl(m^{-1}(Z_1),\; Z_0,\; m^{-1}(Z_4),\; m^{-1}(Z_5),\; Z_1,\; Z_3,\; m^{-1}(Z_7),\; Z_5\bigr), \\
 \tau_m(v) &= \bigl(Z_0,\; Z_1,\; Z_1,\; Z_3,\; Z_4,\; Z_5,\; Z_5,\; Z_7\bigr).
\end{align*}
One verifies at a glance that $v_4=m(v_0)$ and $v_7=m(v_3)$, so $P(v)=0$
by~\eqref{eq:fixed-graph-nf}, and hence $P^{\tau_m}(v)=c\,P(v)=0$. Since
$\tau_m(v)$ sweeps out the paired diagonal $\{X_2=X_1,\,X_6=X_5\}$, the
polynomial~$P$ vanishes identically there.

Because $\{X_2=X_1,\,X_6=X_5\}$ leaves $X_7$ unconstrained, both coefficients
$A$ and~$B$ of $P=B+AX_7$ vanish on it, and hence so does
$D_4=A\,\partial_4B-B\,\partial_4A\ne0$. Thus some irreducible factor $q\mid D_4$
vanishes on $\{X_2=X_1,\,X_6=X_5\}$. By face-supported factorization, $\supp(q)$
lies in one of the four sets
\[
 \{0,1,2\}, \qquad \{3,5,6\}, \qquad \{0,1,3,5\}, \qquad \{0,2,3,6\}.
\]
The identification $\{X_2=X_1,\,X_6=X_5\}$ is injective on each of the last two
sets, so no nonzero polynomial supported there vanishes; on $\{0,1,2\}$ it
forces $(X_1-X_2)\mid q\mid D_4$, and on $\{3,5,6\}$ it forces
$(X_5-X_6)\mid q\mid D_4$.

\paragraph{Step~4: Diagonal transfer to three odd-slot root surfaces.}
If $(X_5-X_6)\mid D_4$, restricting to the slice $x_{23}=x_{13}$ makes $y_{123}$
independent of~$x_{12}$, and upper-cube consistency transfers the vanishing to
$X_2=X_1$, forcing $(X_1-X_2)\mid D_4$. Testing the three odd-slot diagonal
slices $x_2=x_1$, $x_3=x_1$, and $x_3=x_2$ then produces the full diagonal triple
\[
 (X_1-X_2)\mid D_4, \qquad
 (X_1-X_3)\mid D_5, \qquad
 (X_2-X_3)\mid D_6.
\]
On each diagonal $X_u=X_v=a$ with paired even slot~$k$, vanishing of~$D_k$ makes
$y=-B/A$ independent of~$X_k$, and four-cube propagation forces $X_7=n_k(a)/d_k(a)$
to depend only on~$a$, with $(n_k,d_k)\ne(0,0)$ of degree at most~$2$ by
multiaffinity of~$P$. This yields three odd-slot root surfaces
\[
 S_{uv} : \quad X_u=X_v=a, \qquad n_k(a)\,A + d_k(a)\,B = 0
\]
for $((u,v),k)\in\{((1,2),4),\,((1,3),5),\,((2,3),6)\}$, corresponding
projectively to $d_k(a)\,X_7=n_k(a)$ on $X_u=X_v=a$.

\paragraph{Step~5: Parity rank at most two.}
Expand $P$ over the even/odd bipartition $E=\{0,4,5,6\}$ and $O=\{1,2,3,7\}$:
\[
 P(X_E,X_O) = \sum_{\mu\subseteq E} X_\mu\, P_\mu(X_O).
\]
Because $S_{12},S_{13},S_{23}$ constrain only the odd variables~$X_O$, every
coefficient $P_\mu$ lies in the subspace $V\subset\K[X_O]_{\mathrm{MA}}$ of
odd-slot multiaffine polynomials vanishing on all three root surfaces; hence the
parity rank of~$P$ is at most $\dim_\K V$. Reduce each $(n_k,d_k)$ to a coprime
pair and set $r_k=n_k/d_k\in\K(a)\cup\{\infty\}$.

\begin{itemize}[leftmargin=*,itemsep=3pt]
\item \emph{All three roots invertible M\"obius.}
Applying a slotwise M\"obius pullback in~$X_7$ preserves parity rank and
normalizes $r_6(a)=a$, so $S_{23}=\{X_2=X_3=X_7\}$.
If $r_4=r_5=\mathrm{id}$ as well, then for any $Q\in V$ the specialization
$Q|_{X_7=X_3}$ has degree at most~$2$ in~$X_3$ and vanishes at $X_1=X_3$ and
$X_2=X_3$, forcing
\[
 Q|_{X_7=X_3} = c_1(X_1-X_3)(X_2-X_3) \qquad (c_1\in\K).
\]
Subtracting $c_1(X_1-X_3)(X_2-X_7)\in V$ leaves a polynomial divisible by
$X_3-X_7$, hence of the form $(X_3-X_7)R(X_1,X_2)$; vanishing on
$S_{12}=\{X_1=X_2=X_7\}$ then forces $R=c_2(X_1-X_2)$, so $\dim_\K V=2$.

\smallskip\noindent
If instead $r_5(a)=(pa+q)/(ra+s)\ne a$, then vanishing on $S_{23}$ and~$S_{13}$
alone already restricts~$V$ to the $2$-dimensional subspace spanned by
\begin{align*}
 B_0 &= (X_1-X_3)(X_2-X_7), \\
 B_1 &= (X_2-X_3)(rX_1X_7+sX_7-q)
        + p\bigl(X_1X_3-X_1X_7-X_2X_3+X_3X_7\bigr),
\end{align*}
and symmetrically if $r_4\ne\mathrm{id}$.

\item \emph{Constant or quadratic roots.}
If any $r_k$ is constant, normalizing it to~$\infty$ via a slotwise M\"obius
map on~$X_7$ forces the corresponding diagonal difference to divide~$A$; the
remaining two root surfaces then force $\dim_\K V\le2$ unless an odd-slot
factor divides~$P$, contradicting irreducibility and full support.
Finally, if some coprime pair $(n_k,d_k)$ has degree~$2$ (say on~$S_{12}$),
then because $P|_{X_1=X_2=a}$ has degree at most~$2$ in~$a$, all $a$-dependence
factors out cleanly as
\[
 P|_{X_1=X_2=a} = E(X_E,X_3)\,\bigl(d_4(a)X_7-n_4(a)\bigr).
\]
Combining this factorization with a second root surface either forces
$(X_1-X_2)\mid P$ (impossible) or collapses the parity flattening of~$P$ to
rank at most~$2$.
\end{itemize}
In every case $P$ has parity rank at most two, so $\Tri(P)$ holds and
Corollary~\ref{cor:tri-rank} places $P$ in $\mathcal N_{\mathrm i}/\declsim$.
\end{proof}

Three such product surfaces already characterize $\mathrm{sBKP}$ rigidly over
every field:

\begin{proposition}[Three-product-surface rigidity of $\mathrm{sBKP}$]\label{prop:rigid}
Over \emph{every} field $\K$, the multiaffine polynomials vanishing on
$\{X_{3+k}=m_k(X_0),\,X_7=m_k'(X_{4-k})\}$ ($k=1,2,3$) for invertible M\"obius
maps $m_k,m_k'\in\mathrm{GL}_2(\K)$ form a one-dimensional space spanned by the
corresponding slotwise M\"obius pullback of $\mathrm{sBKP}$ (for
$m_k=m_k'=\mathrm{id}$, spanned by $\mathrm{sBKP}$ itself), and hence have
parity rank~$2$.
\end{proposition}

\section{Regular diagonal roots and regular level data}\label{sec:regular}

The first two regimes expand a generically agreeing rule around a regular
special solution of the four-cube system and solve the cross identities order
by order in a formal dilation parameter $\varepsilon$.

\subsection{The linear Segre theorem in every dimension}\label{sec:segre-general}
Let $V_d=\{0,1\}^d$, with top vertex $\mathbf1$. Place the same linear
rule $L_c(x)=\sum_{v\in V_d}c_vx_v$ on every facet of a $(d+1)$-cube,
using the inherited order after deleting the fixed coordinate. Normalize
$c_{\mathbf1}=1$. Values at vertices of weight at most $d-1$ determine
the $d+1$ lower-facet tops; consistency means that the upper facets then
give the same final value for every choice of these data.

\begin{theorem}[Linear Segre theorem]\label{thm:segre-general}
Over any commutative ring, the normalized rule $L_c$ is consistent if and
only if, for $a_k=c_{\mathbf1-e_k}$,
\[
 c_v=\prod_{k:v_k=0}a_k.
\]
Equivalently, $L_c=\prod_{k=0}^{d-1}(a_k+T_k)x_{\mathbf0}$, where $T_k$
raises coordinate $k$.
The parameters may be zero or zero divisors.
\end{theorem}

\begin{proof}
For sufficiency, write $s_a(v)=\prod_{k:v_k=0}a_k$. For a vector
$\beta\in R^{d+1}$, the full-cube sum
$E_\beta(f)=\sum_ws_\beta(w)f(w)$ splits at coordinate $i$ as
\[
 E_\beta(f)=\beta_i F^{\beta^{(i)}}_{i,0}(f)
                    +F^{\beta^{(i)}}_{i,1}(f),
\]
where $\beta^{(i)}$ deletes entry $i$ and $F^\gamma_{i,b}$ is the
$s_\gamma$ rule on facet $(i,b)$. Repeat $a_p$ in adjacent positions
$p,p+1$ to obtain $\beta$. The two deleted vectors both equal $a$.
Thus, when the lower facets vanish, adjacent upper-facet residuals agree.
Their top coefficients are $1$, so their solved top values agree as well.

For necessity, let $c_Z$ denote the coefficient at the vertex with zero
set $Z$. For any initial-data vertex $u$, extend its unit datum to satisfy
the lower facets: subtract its residual on lower facet $i$ at that facet's
unique top vertex. This uses only the unit top coefficient. Choose the vertex
$u\in V_{d+1}$ with $u_d=1$ and zero set $Z\subseteq\{0,\ldots,d-1\}$, $|Z|\ge2$,
and put $m=\max Z$. Compare the coefficients of this datum in the top values
from upper facets $d$ and $m$. The terms contributed by every lower facet
$k\ne m$ cancel, leaving
\[
 0=-c_Z+a_m c_{Z\setminus\{m\}}.
\]
Together with $c_\varnothing=1$ and $c_{\{k\}}=a_k$, induction proves
the required product formula. No division is used.
\end{proof}

In tensor terms, a normalized linear rule on $V_d=\{0,1\}^d$ is an element
$c\in(R^2)^{\otimes d}$, and consistency holds if and only if
$c=\bigotimes_{k=0}^{d-1}(a_ke_0+e_1)$ is a rank-$1$ decomposable tensor on the
Segre cone over~$R$ (strictly distinct from the global coefficient tensor in
$(\K^2)^{\otimes8}$ of Section~\ref{sec:rank-geometry}).
The inherited slot order is essential: unlike Atkinson's direction-dependent
cyclic-face linear classification~\cite{Atkinson2009}, Theorem~\ref{thm:segre-general}
repeats one ordered rule on every facet as the linear starting point of our
nonlinear proof.

\subsection{Regular diagonal roots}\label{sec:thm5}
Suppose $R$ is a good rule with a regular diagonal root $t$: $R(t,\dots,t)=0$
and $\partial_v R(t,\dots,t)\ne0$ for every $v\in\{0,\dots,7\}$. Translating
the root to $0$, expand $R=\sum_{k=1}^8 P_k$ by homogeneous degree. The
dilated rule $\varepsilon^{-1}R(\varepsilon X)$ satisfies the exact cross
identities order by order in $\varepsilon$.

\begin{lemma}[Segre first jet]\label{lem:segre}
At a regular diagonal root $0$ of any multiaffine generically agreeing rule,
the gradient $(\partial_0 R(0),\dots,\partial_7 R(0))$ has tensor rank one.
When all eight derivatives are nonzero, scaling normalizes the linear part to
\[
 \ell_{p,q,r}=\sum_{v\in\{0,1\}^3} p^{v_1}q^{v_2}r^{v_3} X_v, \qquad pqr\ne0.
\]
\end{lemma}

\begin{proof}
Differentiate the consistency identities at the constant solution.
The normalized first derivatives satisfy the linear consistency condition,
so Theorem~\ref{thm:segre-general} applies. Setting $(p,q,r)=(a_0^{-1},a_1^{-1},a_2^{-1})$
switches from the top-vertex normalization $c_{\mathbf1}=1$ of
Theorem~\ref{thm:segre-general} to the bottom-vertex normalization $c_0=1$;
nonzero derivatives put $(p,q,r)$ in the torus $(\K^\times)^3$ of the Segre cone.
\end{proof}

The same differentiation applies in any dimension whenever all required
facet evaluations are regular at the constant solution.
This tensor of first derivatives is distinct from the polynomial coefficient
flattenings in Corollary~\ref{cor:tri-rank}.

\subsection{Successive jet deformations and cubic directions}\label{sec:jet-deformations}
Over a characteristic-zero field, normalize a regular constant solution to
zero and the top derivative to $1$, writing $R=L+\sum_{n\ge2} P_n$ with
$P_n$ homogeneous of degree $n$. Let $J_n(R)$ be the homogeneous degree-$n$
part of the differences between the upper evaluations, and let $D_L$ be
their first variation at $L$. Assigning weight $k-1$ to $P_k$ and expanding
the rational expressions of $\varepsilon^{-1}R(\varepsilon X)$ shows that any term
combining $P_n$ with a further nonlinear jet has weight strictly greater than
$n-1$; hence formal inversion of the solving pivots yields the
\emph{deformation equation}
\begin{equation}\label{eq:jet-deform}
 J_n(R) = D_L(P_n) + \Phi_n(P_2,\dots,P_{n-1}),
\end{equation}
where $\Phi_n$ has weight $n-1$ and depends only on the lower jets.
Each degree is therefore an inhomogeneous linear problem. If
$T_n(L):=\ker D_L$ vanishes for all $n>m$, then two consistent rules agreeing
through degree $m$ coincide, because their first differing term would lie in
$T_n(L)$.

A common M\"obius change fixing zero gives the universal quadratic gauge
direction
\[
 R\left(\frac{X}{1+sX}\right)\prod_v(1+sX_v)
 = L + P_2 + s\sum_{v<w}(c_v+c_w)X_vX_w + \text{higher terms},
\]
contributing $\sum_{v<w}(c_v+c_w)X_vX_w$ to $T_2(L)$. Extra kernel vectors
at exceptional parameters are only infinitesimal candidates; subsequent
inhomogeneous equations~\eqref{eq:jet-deform} decide whether they extend.
For instance, the quadratic truncation of the M\"obius deformation of
$\ell_{2,3,5}$ satisfies orders $1$ and $2$ but fails order $3$ for a nonzero
deformation parameter. Resonant homological equations of this kind parallel
Petrera--Suris~\cite{PetreraSuris2017} and classical Poincar\'e--Dulac normal
forms~\cite{CressonRaissy2012,RomanovskiWalcher2026}.

At sign and zero multipliers, a universal cubic direction appears in every
dimension.

\begin{proposition}[Cubic direction at sign and zero multipliers]\label{prop:cubic-dir}
Let $c_v=\prod_{k:v_k=0} a_k$ with $a_k\in\{0,1,-1\}$ over any commutative
ring. Then the third elementary symmetric polynomial $e_3(c_v X_v)$ lies in
the kernel of the first-variation operator $D_L$.
\end{proposition}

\begin{proof}
The facet identity in the proof of Theorem~\ref{thm:segre-general} places
every power gauge $\sum_v c_v X_v^n$ and every multiple of $L=\sum_v c_v X_v$
in $\ker D_L$. Setting $y_v=c_v X_v$, Newton's identity reads
\[
 3 e_3(y) = p_3(y) - e_1(y)\bigl(p_2(y) - e_2(y)\bigr).
\]
Since $a_k\in\{0,1,-1\}$ implies $c_v^3=c_v$, we have
$p_3(y)=\sum_v c_v X_v^3\in\ker D_L$ and $e_1(y)=L$, so $3e_3(y)\in\ker D_L$.
Working first over the integer polynomial ring permits cancelling $3$, and
specialization extends the identity to every commutative ring.
\end{proof}

At a sign character ($a_k\in\{\pm1\}$), a formal logarithmic substitution
converts $L$ into $\prod_{c_v=1}(1+\tau X_v)=\prod_{c_v=-1}(1+\tau X_v)$,
whose cubic jet is $e_3(c_v X_v)$; this explains why complementary multiaffine
binomials emerge precisely at the sign characters of the Segre torus.

For $L=\ell_{p,q,r}$ ($pqr\ne0$), $\ker D_L$ exceeds the M\"obius gauge only on
$p=r=-1$ and at the eight sign characters $p,q,r\in\{\pm1\}$, and vanishes for
degrees $4\le k\le8$. Splitting into the five jump strata of
Figure~\ref{fig:thm5-jumps} and verifying kernel dimensions and higher-order
lifting obstructions via explicit polynomial left inverses over the parameter
ring (checked exhaustively in Lean~4) determines $R$ rigidly in every case:

\begin{theorem}[Classification at a regular constant root]\label{thm:thm5}
Every good rule $R$ with a regular constant root is declared equivalent (by
a translation, a common M\"obius map fixing the root, and a scalar) to a
linear rank-one rule, an edge quadric, a Miwa form, one of the seven
complementary binomials $X_A-X_{A^c}$, or $\prod_v X_v-1$, and hence lies in
$\mathcal N_{\mathrm i}/\declsim$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.84, transform shape, >=Latex,
  jbox/.style={leaf,text width=2.55cm,minimum height=2.15cm}]
 \node[box,minimum width=14.6cm,minimum height=0.68cm] (top) at (7.30,2.55)
   {Regular diagonal root $0$ with full-support gradient $\implies$ rank-one first jet $\ell_{p,q,r}$,\; $(p,q,r)\in(\K^\times)^3$ (Lemma~\ref{lem:segre})};

 \node[jbox] (ca) at (1.42,0.35)
   {\textbf{Case (a)}\\Generic $(p,q,r)$\\off line \& signs\\[2pt]$\ker D_L =$ gauge\\$\Rightarrow$ affine $\ell_{p,q,r}$};
 \node[jbox] (cb) at (4.36,0.35)
   {\textbf{Case (b)}\\Line $p=r=-1$,\\$q\ne\pm1$\\[2pt]degree-$2$ jump\\$\Rightarrow$ edge quadric};
 \node[jbox] (cc) at (7.30,0.35)
   {\textbf{Case (c)}\\$6$ remaining sign\\characters $\pm1$\\[2pt]binomial lifts\\$\Rightarrow$ $B_A(1)$};
 \node[jbox] (cd) at (10.24,0.35)
   {\textbf{Case (d)}\\$(p,q,r)=(-1,1,-1)$\\line $\cap$ sign\\[2pt]$\Rightarrow$ edge, $B_A(1)$};
 \node[jbox] (ce) at (13.18,0.35)
   {\textbf{Case (e)}\\$(-1,-1,-1)$\\all-minus corner\\[2pt]$\Rightarrow$ Miwa, $B_{1237}$,\\$\prod X_v-1$};

 \foreach \n in {ca,cb,cc,cd,ce} {
   \draw[->,thick] (top.south -| \n.north) -- (\n.north);
 }
\end{tikzpicture}
\caption{The five jump regimes of the linearized cross operator $D_L$ in
$(p,q,r)\in(\K^\times)^3$ for Theorem~\ref{thm:thm5}. The same
five-stratum jump structure governs the consistent-pair operator in
Theorem~\ref{thm:thm12}, generating the level twists of these
families.}
\label{fig:thm5-jumps}
\end{figure}

\subsection{Regular level data}\label{sec:thm12}
If $R$ admits a regular level datum $x_I=a_{|I|}$ (nonzero slopes and all eight
partial derivatives nonzero at both level cubes), expanding around it yields a
consistent pair $(R_{\mathrm{lo}},R_{\mathrm{up}})$ sharing a rank-one first
jet whose linearized pair operator has the same five-regime jump structure as
Figure~\ref{fig:thm5-jumps}. Transporting the classified pairs back by a common
M\"obius map and level twist yields precisely the level twists of
Theorem~\ref{thm:thm5}:

\begin{theorem}[Classification at a regular level solution]\label{thm:thm12}
Every good rule $R$ with a regular level solution is a common M\"obius
image of a level twist of a rule from Theorem~\ref{thm:thm5}: an affine
rank-one rule, a Miwa form, an edge quadric, a binomial $X_A-\kappa X_{A^c}$,
or $\prod_v X_v-\kappa$. Consequently it is equivalent to a member of
$\mathcal N_{\mathrm i}$.
\end{theorem}

\section{Rules vanishing on the level subspace}\label{sec:conjS}

Rules vanishing identically on the level subspace
$\tilde\Lambda=\{X_1=X_2=X_3,\ X_4=X_5=X_6\}$ are singular at every level
datum. They are completely characterized by the following theorem.

\begin{theorem}[Schwarzian BKP characterization]\label{thm:conjS}
Let $R$ be a good rule vanishing on $\tilde\Lambda$. Then
$R=c\cdot\mathrm{sBKP}^\gamma$ for some $c\ne0$ and $\gamma\in\mathrm{GL}_2(\K)$;
in particular it is equivalent to a member of $\mathcal N_{\mathrm i}$.
\end{theorem}

The proof splits by the order of vanishing of $R$ along the level ideal
$I_{\tilde\Lambda}=(X_1-X_3,X_2-X_3,X_4-X_6,X_5-X_6)$
(Figure~\ref{fig:conjS-tree}).

\begin{lemma}[Order bound and $W_2$ normal form]\label{lem:level-order}
A multiaffine polynomial vanishes on $\tilde\Lambda$ if and only if it belongs
to $I_{\tilde\Lambda}$. No nonzero multiaffine polynomial lies in
$I_{\tilde\Lambda}^3$. Every multiaffine polynomial in $I_{\tilde\Lambda}^2$
lies in a $64$-dimensional space $W_2$ with unique tensor representation
\begin{equation}\label{eq:w2-nf}
 P = \sum_{a,b=1}^2 \Delta_a \Delta'_b\, F_{ab}(X_0, X_{\bar a}, X_{\bar b'}, X_7),
\end{equation}
where $\Delta=(X_1-X_3,X_2-X_3)$, $\Delta'=(X_4-X_6,X_5-X_6)$,
$\bar a=(2,1)$, $\bar b'=(5,4)$, and each $F_{ab}$ is multiaffine in four
variables.
\end{lemma}

Thus a nonzero rule vanishing on $\tilde\Lambda$ has order either $2$ or $1$.
We classify the former and exclude the latter.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.73, transform shape, >=Latex]
 \node[box,minimum width=11.6cm,minimum height=0.76cm] (root) at (8.75,4.95)
   {Good rule $R$ with $R|_{\tilde\Lambda}\equiv 0$:\; $R\in I_{\tilde\Lambda}$, while no nonzero multiaffine rule lies in $I_{\tilde\Lambda}^3$ (Lemma~\ref{lem:level-order})};

 \node[box,minimum width=7.4cm,minimum height=0.74cm] (o2) at (4.15,3.35)
   {\textbf{Order $2$ (\S\ref{sec:conjS2}):} $R\in I_{\tilde\Lambda}^2$ (vanishing on both triple diagonals)};
 \node[box,minimum width=7.4cm,minimum height=0.74cm] (o1) at (13.35,3.35)
   {\textbf{Order $1$ (\S\ref{sec:conjS1}):} $R\in I_{\tilde\Lambda}\setminus I_{\tilde\Lambda}^2$};

 \coordinate (rdrop) at ($(root.south)!0.5!(root.south |- o2.north)$);
 \draw[->,thick] (root.south) -- (rdrop) -| (o2.north);
 \draw[->,thick] (root.south) -- (rdrop) -| (o1.north);

 \node[finalbox,text width=3.55cm,minimum height=2.15cm,align=center] (cj) at (1.90,0.95)
   {Diagonal subspace ($S_i=0$)\\Factorization of $F$\\$\Rightarrow$ parity rank $\le2$\\$\Rightarrow c\cdot\mathrm{sBKP}^\gamma$};
 \node[leaf,text width=4.35cm,minimum height=2.15cm,align=center] (cs) at (6.40,0.95)
   {Complement (some $S_i\ne0$)\\Diagonal-root Wronskian rigidity\\$\Rightarrow$ parity rank $\le2$\\$\Rightarrow c\cdot\mathrm{sBKP}^\gamma$ (purely algebraic)};

 \coordinate (o2drop) at ($(o2.south)!0.5!(o2.south |- cj.north)$);
 \draw[->,thick] (o2.south) -- (o2drop) -| (cj.north);
 \draw[->,thick] (o2.south) -- (o2drop) -| (cs.north);

 \node[leaf,text width=3.55cm,minimum height=2.15cm,align=center] (s1ac) at (10.90,0.95)
   {Sub-cases (A), (C)\\(A): first-jet elim.\ $\to\bot$\\(C): complement $\mathrm{op}$\\reduces to (A), (B)};
 \node[leaf,text width=5.15cm,minimum height=2.15cm,align=center] (s1b) at (15.80,0.95)
   {Sub-case (B) (fixed exit): \textbf{empty}\\$\bullet$ generic: linear factor $X_7-y^*$\\$\bullet$ degenerate strata: pole cascades,\\Wronskian, $\Pi_2$, \& M\"obius obstr.\\(exhaustively verified in Lean~4)};

 \coordinate (o1drop) at ($(o1.south)!0.5!(o1.south |- s1ac.north)$);
 \draw[->,thick] (o1.south) -- (o1drop) -| (s1ac.north);
 \draw[->,thick] (o1.south) -- (o1drop) -| (s1b.north);
\end{tikzpicture}
\caption{Case structure of the proof of Theorem~\ref{thm:conjS}. Order~$2$
closes directly via diagonal-root rigidity and Case-J factorization
(Section~\ref{sec:conjS2}), while every order-$1$ branch leads to a
contradiction (Section~\ref{sec:conjS1}).}
\label{fig:conjS-tree}
\end{figure}

\subsection{Order two: direct diagonal-root rigidity and Case-J closure}\label{sec:conjS2}
By~\eqref{eq:w2-nf}, every multiaffine polynomial $R\in I_{\tilde\Lambda}^2$
vanishes separately on the odd triple diagonal $\{X_1=X_2=X_3\}$ and on the
even triple diagonal $\{X_4=X_5=X_6\}$. Conversely, over any infinite field,
every multiaffine polynomial vanishing on both triple diagonals belongs to
$I_{\tilde\Lambda}^2$. Writing the $2\times2$ block matrix of~\eqref{eq:w2-nf} as
\[
 F = \begin{pmatrix} -f & f+S_3 \\ f+S_1 & S_2 \end{pmatrix},
\]
the $64$-dimensional space $W_2$ splits into the $16$-dimensional diagonal
subspace ($S_1=S_2=S_3=0$, referred to as \emph{Case~J}) and its complement. A
self-contained, purely algebraic argument proves that every good rule in $W_2$
has parity rank at most two over \emph{every} infinite field:
\begin{enumerate}[label=\textup{(\arabic*)},itemsep=1pt]
\item \emph{Direct Case-J factorization:}
when $S_1=S_2=S_3=0$, restricting the cross identity to $x_2=x_1$ forces the
cleared resultant of $F(x,a,x_{12},\cdot)$ and $F(a,x_{12},\cdot,T)$ to vanish
identically; factoring $F$ according to its irreducible components either
splits $F=G(z_0,z_2)H(z_1,z_3)$ (giving parity rank $\le2$) or produces a
univariate factor contradicting irreducibility or full support.
\item \emph{Non-Case-J diagonal-root rigidity:} expanding $R$ on the three odd
coincidence slices $\{X_2=X_3\},\{X_1=X_3\},\{X_1=X_2\}$ yields three rational
top roots $r_1,r_2,r_3$ whose Wronskians vanish in the complementary even slots
under ordered specializations and $\rho$-reversal, again forcing parity rank
$\le2$.
\end{enumerate}

Combining both parts with Corollary~\ref{cor:tri-rank} places every good rule
$R\in I_{\tilde\Lambda}^2$ in $\mathcal N_{\mathrm i}$ up to $\declsim$,
and since $R$ vanishes on $\tilde\Lambda$, it must be $c\cdot\mathrm{sBKP}^\gamma$.

\subsection{First-order vanishing is impossible}\label{sec:conjS1}
Now suppose $R\in I_{\tilde\Lambda}\setminus I_{\tilde\Lambda}^2$. Expanding
the leading normal linear terms along $\tilde\Lambda$ yields three structural
sub-cases:
(A)~a non-degenerate normal first jet, excluded directly by first-order cross
elimination;
(C)~the dual configuration under vertex complementation $\mathrm{op}$, which
reduces immediately to~(A) or~(B); and
(B)~a fixed-exit normal blow-up, where generic normal directions force a global
linear factor $X_7-y^*$, contradicting irreducibility.

Along the degenerate blow-up loci of sub-case~(B), the vanishing pattern of the
lower normal form, possible vanishing on the even triple diagonal
$\Pi_2=\{X_4=X_5=X_6\}$, and degeneracy of the upper normal multiplier
partition the remaining configurations into finitely many discrete support
strata. Every such stratum is excluded in characteristic zero by four recurring
algebraic obstructions: pole cancellation across cleared pairs (yielding linear
cascades on the upper coefficients), Wronskian cancellation and $\rho$-reversal
across partially covered odd slots, singular-point exclusions along $\Pi_2$,
and second-pair M\"obius or constant-exit obstructions when the upper normal
multiplier vanishes identically. The exhaustive finite branch check across all
degenerate blow-up strata is formally verified in Lean~4. This completes
Theorem~\ref{thm:conjS}.

\section{The residual singular case}\label{sec:residual}

We now show that the remaining classification regime is empty through a doubly
singular split analysis (Figure~\ref{fig:rds-tree}).

\begin{theorem}[Exclusion of the residual regime]\label{thm:residual}
No good rule $R$ over $\K$ satisfies $R|_{\tilde\Lambda}\not\equiv0$ while
admitting no regular constant or level solution. Consequently Regimes~(1)--(3)
exhaust all good rules, and in particular every residual rule vacuously lies in
$\mathcal N_{\mathrm i}$ up to $\declsim$.
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.74, transform shape, >=Latex]
 \node[box,minimum width=15.6cm,minimum height=0.80cm] (rtop) at (7.80,6.55)
   {Residual good rule $R$: $\neg\mathrm{RegJet}$, $\neg\mathrm{LevelReg}$, $R|_{\tilde\Lambda}\not\equiv0$
   $\xrightarrow{\text{splitting}}$ split $R|_{\tilde\Lambda}$
   $\xrightarrow{\text{singular}}$ doubly singular
   $\xrightarrow{\text{normal frame}}$ four shapes};

 \node[box,minimum width=3.45cm,minimum height=0.98cm] (d1)  at (1.72,4.85)
   {\textbf{D1 shape} (\S\ref{sec:rds-reduce})\\$S_0(x,p)c_0(p,q,y)\varsigma_2(q)$};
 \node[box,minimum width=3.70cm,minimum height=0.98cm] (d2m) at (5.75,4.85)
   {\textbf{D2 nonconstant} (\S\ref{sec:rds-reduce})\\$S_0 c_{02}(q,y)\varsigma_{\mathrm{rem}}$};
 \node[box,minimum width=3.35cm,minimum height=0.98cm] (d2p) at (9.80,4.85)
   {\textbf{D2 const $(1,0),(2,0)$}\\$\deg_p\ge1$, $y=y_0$};
 \node[box,minimum width=3.55cm,minimum height=0.98cm] (d20) at (13.85,4.85)
   {\textbf{D2 const $(0,0)$} (\S\ref{sec:rds-beta})\\$M(x,p)(q-q_0)^2(y-y_0)$};

 \foreach \n in {d1,d2m,d2p,d20} {
   \draw[->,thick] (rtop.south -| \n.north) -- (\n.north);
 }

 \draw[->,very thick,dashed] (d2p.south) -- ++(0,-0.65)
   -| node[pos=0.25,below=3pt,fill=white,inner sep=2pt,font=\scriptsize\itshape]
   {vertex complement $\mathrm{op}$ (Cor.~\ref{cor:d2-complement})} ([xshift=0.85cm]d2m.south);

 \node[leaf,minimum width=3.95cm,minimum height=2.68cm] (d1l) at (1.98,1.35)
   {\textbf{D1 $\Rightarrow\bot$ (Lem.~\ref{lem:rds-divisor})}\\[2pt]
    \emph{Nonbinary:}\\rank-$1$ pivot rows $+$ elim.\\[2pt]
    \emph{Binary:} $G_{4,5,6}=0$\\$\to$ sparse alternating family\\$\to$ submersive minor $\bot$};

 \node[leaf,minimum width=5.10cm,minimum height=2.68cm] (d2ml) at (7.30,1.35)
   {\textbf{D2 moving $\Rightarrow\bot$ (\S\ref{sec:rds-reduce})}\\[2pt]
    First-jet support regimes:\\
    mixed-row (rat.\ invariants),\\
    pure level-$2$ (polar/quad.\ pivot),\\
    edge supports (affine/M\"obius obstr.)\\
    (exhaustively verified in Lean~4)};

 \node[leaf,minimum width=4.95cm,minimum height=2.68cm] (d20l) at (13.12,1.35)
   {\textbf{D2 $(0,0)\Rightarrow\bot$ (\S\ref{sec:rds-beta})}\\[2pt]
    \emph{Step 1} ($G\ne0\Rightarrow\bot$):\\
    mixed, singleton, pair ($M_r(t)^tL_r(t)=I$)\\[2pt]
    \emph{Step 2} ($G=0$): Hessian $N(a,b,c,d)$\\
    covector rank (Thm.~\ref{thm:hessian-rigid})\\
    $+$ $1\mathrm{D}$ cocycle line $\to$ Lem.~\ref{lem:rds-weighted}};

 \draw[->,thick] (d1.south) -- (d1.south |- d1l.north);
 \draw[->,thick] ([xshift=-0.45cm]d2m.south) -- ([xshift=-0.45cm]d2m.south |- d2ml.north);
 \draw[->,thick] (d20.south) -- (d20.south |- d20l.north);
\end{tikzpicture}
\caption{Complete exclusion architecture for the residual doubly singular split
class (Theorem~\ref{thm:residual}). Dashed arrow: vertex complementation
reduces constant-exit shapes $(1,0)$ and $(2,0)$ to the nonconstant-exit D2
exclusion.}
\label{fig:rds-tree}
\end{figure}

\subsection{Level splitting, divisor cancellation, and D1/D2-moving exclusions}\label{sec:rds-reduce}
Let $R=AX_7+B$ be a good rule with $R|_{\tilde\Lambda}\not\equiv0$ and no
regular level solution. Three structural reductions narrow $R|_{\tilde\Lambda}$
to four explicit factorizations:
\begin{enumerate}[leftmargin=*,itemsep=1pt]
\item \emph{Level splitting:} writing $R|_{\tilde\Lambda}=P(a_0,a_1,a_2,y)$,
consistency in characteristic zero forces either a regular level solution or a
factorization $(b_1a_0+b_0)(\gamma y+\delta)$ with coefficients in $a_1,a_2$
(vanishing of the $a_0$-Wronskian).
\item \emph{Doubly singular split class:} any generically agreeing split rule
with a regular level datum factors as content times a face, edge, or vertex
kernel, contradicting irreducibility and full support. Because vertex
complementation $\mathrm{op}$ preserves $\GA$ and level splitting, neither $R$
nor $R^{\mathrm{op}}$ has a regular level datum.
\item \emph{Normal-frame dichotomy:} a common M\"obius map makes both endpoint
degrees of $R|_{\tilde\Lambda}$ equal to~$1$. Writing
$(x,p,q,y)=(a_0,a_1,a_2,y)$, mutual singular divisibility forces
$R|_{\tilde\Lambda}$ into one of three shapes:
\emph{D1} ($S_0(x,p)\,c_0(p,q,y)\,\varsigma_2(q)$ with $c_0$ irreducible and
affine in $y$),
\emph{nonconstant-exit D2} ($c\,S_0(x,p)\,c_{02}(q,y)\,\varsigma_{\mathrm{rem}}(q)$
with $\deg_q c_{02}\in\{1,2\}$),
or \emph{constant-exit D2} ($M(x,p)\,q_0(q)\,(y-y_0)$, split into positive
$p$-degree shapes $(1,0),(2,0)$ and the $(0,0)$ shape $M(x,p)(q-q_0)^2(y-y_0)$).
\end{enumerate}

The main algebraic mechanism across the residual cases is formal cancellation
of coprime pivots:

\begin{lemma}[Formal pivot divisibility]\label{lem:rds-divisor}
Let $A,B\in\K[X_1,\dots,X_n]$ be coprime with $A\ne0$, and let $U_i$ be formal
maps over a field extension $L/\K$ satisfying $A(U_i)B(U_j)=A(U_j)B(U_i)$. If
the Jacobian of $U_j$ is surjective (or more generally if $U_j$ is flat), then
$A(U_j)\ne0$ and $A(U_j)$ divides every $A(U_i)$ in the source power-series
ring.
\end{lemma}

\begin{proof}
Write $R=\K[X_1,\dots,X_n]$, $S=L[[t_1,\dots,t_m]]$, and $\varphi_j:R\to S$ for
the substitution $f\mapsto f(U_j)$. Setting $p=U_j(0)\in L^n$ and
$Y_r=X_r-p_r$, we first establish that $\varphi_j$ is flat whenever the
Jacobian of~$U_j$ at~$0$ is surjective. In that case ($m\ge n$), after
permuting $t_1,\dots,t_m$, the formal inverse function theorem identifies
$S\cong L[[Y_1,\dots,Y_n]][[t_{n+1},\dots,t_m]]$, factoring $\varphi_j$ into
three maps:
\[
\begin{tikzcd}[column sep=4.5em]
 R = \K[X] \arrow[r, "\text{base change}"] &
 L[X] \arrow[r, "\text{compl.\ at } p"] &
 L[[Y]] \arrow[r, hook, "\widehat\varphi_j"] &
 L[[Y]][[t_{n+1},\dots,t_m]] \cong S,
\end{tikzcd}
\]
where $\widehat\varphi_j(Y_r)=U_{j,r}(t)-p_r$. Base change from~$\K$ to~$L$ is
flat because $L$ is free over~$\K$; translation $X_r\mapsto p_r+Y_r$ followed by
completion at $(Y_1,\dots,Y_n)$ in the Noetherian ring $L[X]$ is flat; and
$\widehat\varphi_j$ is the canonical flat inclusion of a power-series ring.
Hence the composite $\varphi_j:R\to S$ is flat.

Now assume $\varphi_j$ is flat. Since $R$ is an integral domain and $A\ne0$,
multiplication by~$A$ is injective on~$R$; tensoring
$0\to R\xrightarrow{\cdot A} R$ with the flat $R$-module~$S$ shows that
$A(U_j)$ is a nonzerodivisor in $S\ne0$, so $A(U_j)\ne0$.

Similarly, because $R$ is a unique factorization domain and $A,B$ are coprime,
$A\mid Bc$ implies $A\mid c$ in~$R$, so multiplication by~$B$ is injective on
$R/(A)$. Flat base change along~$\varphi_j$ (tensoring over~$R$ with~$S$)
preserves this exactness and produces the commutative diagram with exact rows
\[
\begin{tikzcd}[column sep=3.0em, row sep=2.2em]
 0 \arrow[r] &
 R/(A) \arrow[r, "\cdot B"] \arrow[d, "\varphi_j"'] &
 R/(A) \arrow[d, "\varphi_j"] \\
 0 \arrow[r] &
 S/\bigl(A(U_j)\bigr) \arrow[r, "\cdot B(U_j)"'] &
 S/\bigl(A(U_j)\bigr)
\end{tikzcd}
\]
showing that $B(U_j)$ is a nonzerodivisor modulo~$A(U_j)$ in~$S$. Reducing the
cross identity
\[
 A(U_i)\,B(U_j) = A(U_j)\,B(U_i) \equiv 0 \pmod{A(U_j)}
\]
in $S/\bigl(A(U_j)\bigr)$ immediately cancels $B(U_j)$ and yields
$A(U_j)\mid A(U_i)$ in~$S$.
\end{proof}

This flat base-change exact sequence is the shared algebraic mechanism behind
divisor cancellation across all residual sub-cases. Index the six-component
lower gradient at a regular lower level point by slots $1,\dots,6$ as
$G=(G_1,G_2,G_3;G_4,G_5,G_6)$. At a singular upper level point,
Lemma~\ref{lem:rds-divisor} forces the four linear upper pivot pullbacks
$p_k=A_1\circ V_k$ to be proportional whenever any upper first jet is
submersive.

In the \emph{D1 shape}, submersive upper minors force rank-one proportionality
of the upper pivot rows: for nonbinary exits ($\partial_p c_0,\partial_q c_0\ne0$),
low-order triangular cross elimination rules out every surviving pivot pattern,
while binary exits normalize to an affine exit $Y(t)=\kappa t+c$ whose
block-triangular submersivity forces $G_4=G_5=G_6=0$; symmetric jet alignment
on $R$ and $R^{\mathrm{op}}$ then restricts $R$ to a sparse alternating family
in $(X_1,X_2,X_3,Y^{-1}(X_7))$ and $(Y(X_0),X_4,X_5,X_6)$, which is ruled out
by a submersive upper minor on the coincidence slice $x_3=x_4$,
$x_{13}=x_{14}$, $x_{23}=x_{24}$.
In the \emph{nonconstant-exit D2 shape}, partially symmetric coincidence slices
and dual-number perturbations constrain the support of the lower gradient~$G$;
every admissible support pattern (mixed-row, pure level-$2$, or single-edge) is
eliminated by rigidity of common rational invariants, second-jet polar or
quadratic-pivot obstructions, or a forced global affine factor contradicting
irreducibility. The exhaustive finite branch checks across the D1 pivot
patterns and nonconstant-exit D2 gradient supports are formally verified in
Lean~4, leaving only the constant-exit D2 shapes.

\subsection{\texorpdfstring{Vertex complementation, constant-exit D2 $(0,0)$, and Hessian rigidity}{Vertex complementation, constant-exit D2 (0,0), and Hessian rigidity}}\label{sec:rds-beta}
Vertex complementation eliminates positive $p$-degree constant-exit shapes
immediately:

\begin{corollary}[Vertex complementation]\label{cor:d2-complement}
No good rule $R$ over $\K$ has a constant-exit D2 shape $(1,0)$ or $(2,0)$.
\end{corollary}

\begin{proof}
Vertex complementation $R^{\mathrm{op}}$ ($X_k\mapsto X_{7-k}$) sends any good
rule of constant-exit D2 shape with $\deg_p\ge1$ to a good rule of
nonconstant-exit D2 shape, contradicting the nonconstant-exit D2 exclusion.
\end{proof}

It remains to exclude the constant-exit D2 $(0,0)$ shape
$M(x,p)(q-q_0)^2(y-y_0)$, normalized to $y_0=0$ (so
$G_1+G_2+G_3=G_4+G_5+G_6=0$). Nonzero lower gradients $G\ne0$ are excluded in
three stages in the Lean~4 formalization: mixed gradients by common rational
invariants and Lemma~\ref{lem:rds-divisor}, pure singleton gradients by slice
dominance, and pure pair gradients $(t,-1-t,1)$ by denominator-free polynomial
left inverses $M_r(t)^t L_r(t)=I$ ($1\le r\le 4$) annihilating any common
projective eigenform.

When $G=0$, the leading lower quadratic term is a nonzero bilinear Hessian
\[
 N = \begin{pmatrix}X_1-X_3 & X_2-X_3\end{pmatrix}
     \begin{pmatrix}a&b\\c&d\end{pmatrix}
     \begin{pmatrix}X_4-X_6\\ X_5-X_6\end{pmatrix},
\]
with singleton-degenerate cases excluded directly. Evaluating $N$ on the four
lower cubes gives quadratic outputs $P,Q,R,S$ in ten variables
$(s_1,\dots,s_4,e,f,g,h,i,j)$ and weighted leading upper maps
$W_1=(s_1;e,f,g;P,Q,R)$, $W_2=(s_2;e,h,i;P,Q,S)$, $W_3=(s_3;f,h,j;P,R,S)$,
$W_4=(s_4;g,i,j;Q,R,S)$ of coordinate weights $(1,1,1,1,2,2,2)$. Their
Jacobians $J_l$ form the $30\times28$ covector matrix
$\mathcal M(v_1,\dots,v_4)=(J_2^tv_2-J_1^tv_1,\,J_3^tv_3-J_1^tv_1,\,J_4^tv_4-J_1^tv_1)$.

\begin{theorem}[Universal Hessian rigidity]\label{thm:hessian-rigid}
Over any characteristic-zero field, for every non-singleton-degenerate nonzero
Hessian $(a,b,c,d)$, all four weighted upper maps $W_1,\dots,W_4$ are dominant
and every rational function with identical pullbacks through $W_1,\dots,W_4$ is
constant.
\end{theorem}

\begin{proof}
Let $F=\K(s_1,\dots,s_4,e,f,g,h,i,j)$. The excluded singleton-degenerate planes
in the Hessian parameter space $(a,b,c,d)$ are
\[
 (a=b=0), \qquad (c=d=0), \qquad (a+c=b+d=0).
\]

\paragraph{Step~1: Kernel-triviality criterion and invariant descent.}
Suppose $\ker\mathcal M(z)=\{0\}$ at some specialization $z\in\K^{10}$. Since
$\mathcal M$ has polynomial entries, this forces $\ker\mathcal M=\{0\}$ over the
function field~$F$, which yields both dominance and rigidity at once:
\begin{itemize}[leftmargin=*,itemsep=2pt]
\item \emph{Dominance:} any $w\in\ker J_l^t$ over~$F$, placed in block~$l$ with
zeros in the remaining three blocks, belongs to $\ker\mathcal M=\{0\}$; hence
every $10\times7$ matrix $J_l^t$ has full rank~$7$ over~$F$, and all four maps
$W_l$ are dominant in characteristic zero.
\item \emph{Rigidity:} if $H\in\K(Y_1,\dots,Y_7)$ satisfies
$H(W_1)=\dots=H(W_4)$, differentiating by the chain rule gives
\[
 J_1^t(\nabla H)(W_1) = J_2^t(\nabla H)(W_2) = J_3^t(\nabla H)(W_3) = J_4^t(\nabla H)(W_4),
\]
so that
\[
 \bigl((\nabla H)(W_1),\;(\nabla H)(W_2),\;(\nabla H)(W_3),\;(\nabla H)(W_4)\bigr)
 \in \ker\mathcal M = \{0\}.
\]
In particular $(\nabla H)(W_1)=0$, whence $\nabla H=0$ by dominance of~$W_1$,
and therefore $H\in\K$ in characteristic zero.
\end{itemize}

\paragraph{Step~2: Reduction to $14$ quadratic equations and face decoupling.}
Decompose each $7$-vector $v_l$ into its four linear-coordinate entries
$\lambda_l$ and three quadratic-coordinate entries:
\begin{align*}
 v_1 &= (\lambda_1;\,p_1,q_1,r_1), &
 v_2 &= (\lambda_2;\,p_2,q_2,u_2), \\
 v_3 &= (\lambda_3;\,p_3,r_3,u_3), &
 v_4 &= (\lambda_4;\,q_4,r_4,u_4).
\end{align*}
The kernel condition $\mathcal M(z)v=0$ equates the four gradients
$\omega_l=J_l^tv_l\in\K^{10}$. Because each edge variable $e,\dots,j$ appears
linearly in exactly two~$W_l$, and each $s_k$ appears linearly only in~$W_k$,
the system splits cleanly: equating the two $\omega_l$ omitting each edge
variable yields $6$ two-term equations (e.g.\ $p_3\,\partial_e P=q_4\,\partial_e Q$),
and equating the three $\omega_l$ ($l\ne k$) along~$\partial_{s_k}$ yields $8$
further linear equations in the $12$ quadratic unknowns alone. Once these $14$
equations force all $12$ quadratic unknowns to vanish, the remaining $16$
components immediately kill $\lambda_1,\dots,\lambda_4$.

Specializing to $h=i=j=0$ annihilates $\nabla_s S$ (since
$S=N(s_2,s_3,s_4;h,i,j)$ is bilinear in $h,i,j$) and decouples the $12$
quadratic unknowns into three $2\times2$ systems for $(p_3,q_4),(p_2,r_4),(q_2,r_3)$,
one $3\times3$ system for $(p_1,q_1,r_1)$, and three $1\times1$ pivots
$\partial_h S,\partial_i S,\partial_j S$ for $u_4,u_3,u_2$. Over an infinite
field ($\mathrm{char}\,\K=0$), a point $z$ where all seven determinant and pivot
polynomials are nonzero exists whenever none vanishes identically. Direct
evaluation shows that all seven are nonzero outside the singleton-degenerate
planes, the three pair-factor planes $(a=c=0)$, $(b=d=0)$, $(a+b=c+d=0)$, the
plane $(a+c=0,\,d=0)$, and the line $(a=d,\,b=-d,\,c=0)$. Symmetrically,
setting $e=f=h=0$ annihilates $\nabla_s P$ and resolves $(d,-d,0,d)$ and
$(-c,b,c,0)$ ($b\ne c$) at explicit $\{0,1,-1\}$ points, while each pair-factor
plane triangularizes directly at a single $\{0,1,-1\}^{10}$ point.

\paragraph{Step~3: The cocycle line $(-b,b,b,0)$ ($b\ne0$).}
Only the line $(a,b,c,d)=(-b,b,b,0)$ ($b\ne0$) remains. Scaling the last three
coordinates of every~$W_l$ by~$b^{-1}$ reduces to
\[
 (a,b,c,d) = (-1,1,1,0),
\]
where explicit $7\times7$ Jacobian minors verify dominance of all four~$W_l$.
Here the bilinear Hessian expands as
\[
 N(u,v,w;E,F,H) = (u-w)(F-E) + (v-w)(E-H),
\]
whose alternating sum across the four lower cubes satisfies the \emph{cocycle
identity}
\[
 P - Q + R - S = 0.
\]
Its differentials span a $3$-dimensional subspace inside $\ker\mathcal M$.
Meanwhile, the $30\times25$ submatrix obtained by omitting the three quadratic
columns of~$W_4$ has trivial kernel over~$F$; hence every vector in
$\ker\mathcal M$ vanishes on the first four (linear) coordinates of~$W_1$.

Let $H\in\K(Y_1,\dots,Y_7)$ be any common rational invariant of $W_1,\dots,W_4$.
By the chain rule, the gradient tuple
$\bigl((\nabla H)(W_1),\dots,(\nabla H)(W_4)\bigr)$ lies in $\ker\mathcal M$,
so $(\partial_{Y_r}H)(W_1)=0$ for $r=1,\dots,4$. Dominance of~$W_1$ then forces
$\partial_{Y_1}H=\dots=\partial_{Y_4}H=0$, so in characteristic zero $H$ descends
to a rational function $H(P,Q,R)\in\K(P,Q,R)$.
Because $P,Q,R$ are algebraically independent and $S=P-Q+R$, the equalities
$H(W_1)=\dots=H(W_4)$ become
\begin{align*}
 H(P,Q,R) &= H\bigl(P,\,Q,\,R+(P-Q)\bigr) \\
          &= H(P,\,R,\,P-Q+R) \\
          &= H(Q,\,R,\,P-Q+R).
\end{align*}
We now eliminate the three variables in turn:
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item By the first equality, viewed as a rational function of~$R$ over the field
$\K(P,Q)$, $H$ is invariant under translation by the nonzero period $P-Q$. In
characteristic zero, a rational function with a nonzero additive period is
constant (its finite pole set over $\overline{\K(P,Q)}$ must be
translation-invariant and hence empty, leaving a periodic polynomial, which is
constant). Thus $H=H_2(P,Q)$ is independent of~$R$.
\item The second equality then becomes $H_2(P,Q)=H_2(P,R)$, eliminating~$Q$ and
leaving $H=H_1(P)$.
\item Finally, the third equality gives $H_1(P)=H_1(Q)$, forcing $H\in\K$.
\end{enumerate}
This completes the proof.
\end{proof}

\begin{lemma}[Finite weighted Taylor obstruction]\label{lem:rds-weighted}
Let $A,B$ be nonzero polynomials with positive target weights, and let formal
inputs have leading terms $\varepsilon^{w_i} W_{l,i}$ with strictly higher
remainders. If every $W_l$ is dominant, their only common rational invariants
are constants, and the cleared cross identities hold for $(A,B)$, then $B=cA$
for some scalar $c$.
\end{lemma}

\begin{proof}
Dominance makes the pullbacks of the lowest weighted homogeneous parts $A_d,B_e$
nonzero, so the leading cross coefficient forces $B_e/A_d$ to be a constant
$c\ne0$ with $e=d$. Subtracting $cA$ from $B$ would leave a nonzero remainder of
strictly higher weighted degree still proportional to $A_d$, a contradiction.
\end{proof}

Applying Lemma~\ref{lem:rds-weighted} and Theorem~\ref{thm:hessian-rigid} over
the function field in the generic level parameters yields $B=cA$, contradicting
coprimality of $A$ and $B$. This proves Theorem~\ref{thm:residual}, and
together with Theorems~\ref{thm:guarded}, \ref{thm:sep}, \ref{thm:thm5},
\ref{thm:thm12}, and~\ref{thm:conjS} completes Theorems~\ref{thm:irr-class}
and~\ref{thm:main-uncond}.

\section{Point quotient and global lattice solutions}\label{sec:pt-and-solutions}

Theorem~\ref{thm:main-uncond} classifies multiaffine cube equations up to the
declared equivalence $\declsim$. We now analyze two principal consequences:
the coarser autonomous point-transformation quotient under $\sim_{\mathrm{pt}}$
(Section~\ref{sec:o2-pt}), and global $\mathbb Z^3$ lattice solutions across
$\mathcal N$, including exact general-solution parametrizations for five
irreducible families, explicit soliton and Pfaffian families for discrete and
Schwarzian BKP, and kernel foliations on the guarded sector
(Section~\ref{sec:solutions}).

\subsection{The autonomous point-transformation quotient}\label{sec:o2-pt}
Under the point-transformation relation $\sim_{\mathrm{pt}}$ of
Definition~\ref{def:pt}, the lattice torus and lattice translations merge
almost all non-homogeneous irreducible rules and continuous level-twist moduli
into minimal normal forms:

\begin{theorem}[Merges under $\sim_{\mathrm{pt}}$]\label{thm:pt-merge}
Let $D(p,q,r)=p(1+q)(1+r)+q(1+p)(1+r)+r(1+p)(1+q)$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item Every homogeneous rule is $\sim_{\mathrm{pt}}$-equivalent to all of its
torus images; in particular the rigid binomials satisfy
$B_A(\kappa)\sim_{\mathrm{pt}}B_A(1)$ for each rigid facet
$A\in\{\{1,4,5,7\},\,\{2,4,6,7\},\,\{3,5,6,7\}\}$, and all Schwarzian BKP level
twists collapse via $\mathrm{sBKP}^\gamma\sim_{\mathrm{pt}}\mathrm{sBKP}$.
\item For $a,b\ne0$, every edge quadric collapses:
$E(a,b,c)\sim_{\mathrm{pt}}E(1,1,0)$.
\item For $s\ne0$ with $(1+p)(1+q)(1+r)=0$ and $D(p,q,r)\ne0$, simple-root
essential affine rules merge with homogeneous affine rules:
$A(s,p,q,r,c)\sim_{\mathrm{pt}}A(s,p,q,r,0)$; when $D(p,q,r)=0$ (double- or
triple-root essential affine rules), every lattice translation fixes
$A(s,p,q,r,c)$.
\end{enumerate}
\end{theorem}

These merges reduce $\mathcal N_{\mathrm i}$ to the minimal seven-family list
$\mathcal N_{\mathrm i}^{\mathrm{pt}}$ of Table~\ref{tab:o2-pt-classes}.
Controlling arbitrary alternating chains of common M\"obius pullbacks and
weight-level affine lattice steps $x_v\mapsto g^{|v|}(x_v)$ rests on three
general orbit lemmas: (i)~every lattice step is invertible; (ii)~the
\emph{master conjugation identity} $h\,g^k=(\det h)^{-k}m^k h$
($m=hg\operatorname{adj}(h)$) moves a lattice step across $h\cdot R$ via the
projective conjugation square (modulo~$\K^\times$)
\[
\begin{tikzcd}[column sep=3.4em, row sep=2.0em]
 R \arrow[r, "h\cdot"] \arrow[d, "(v\mapsto m^{|v|})\cdot"'] &
 h\cdot R \arrow[d, "\mathrm{lat}_g"] \\
 (v\mapsto m^{|v|})\cdot R \arrow[r, "h\cdot"'] &
 \mathrm{lat}_g(h\cdot R)
\end{tikzcd}
\qquad \bigl(m=h\,g\,\operatorname{adj}(h)\bigr);
\]
and (iii)~the \emph{lattice-closure barrier}, whereby a $\rho$-invariant family
$\mathcal R$ traps its entire $\sim_{\mathrm{pt}}$-class inside
$\operatorname{ComOrbit}(\mathcal R)$ iff $(v\mapsto m^{|v|})\cdot R\in\operatorname{ComOrbit}(\mathcal R)$
for every $R\in\mathcal R$ and every $m$ in its common M\"obius stabilizer.
Applying this barrier to each family's stabilizer (conjugation invariance for
$\mathrm{sBKP}^\gamma$, diagonal weight-$3$ stabilizers for $M_{1,r}$,
unipotent stabilizers on $D=0$, upper triangular stabilizers for homogeneous
affine rules, and four lattice-closed binomial strata) yields:

\begin{theorem}[Unconditional point-transformation classification and sharp separation]\label{thm:o2-pt-complete}
Let $\K$ be an algebraically closed field of characteristic zero, and let
$\mathcal N_{\mathrm i}^{\mathrm{pt}}$ be the minimal seven-family list of
Table~\ref{tab:o2-pt-classes} with exact parameter relation
$\mathcal R_{\mathrm i}^{\mathrm{pt}}$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt]
\item \textbf{Irreducible coverage, soundness, and sharp separation:} an
irreducible full-support multiaffine polynomial $R\in\K[X_0,\dots,X_7]$
satisfies $\GA(R)$ if and only if $R\sim_{\mathrm{pt}}S$ for some
$S\in\mathcal N_{\mathrm i}^{\mathrm{pt}}$; every member of
$\mathcal N_{\mathrm i}^{\mathrm{pt}}$ is a good rule; and two valid
representatives are $\sim_{\mathrm{pt}}$-equivalent if and only if
$\mathcal R_{\mathrm i}^{\mathrm{pt}}$ holds (with zero cross-family overlap).
\item \textbf{Full coverage and cross-sector separation:} a general multiaffine
$P$ satisfies $\GA(P)$ if and only if $P\sim_{\mathrm{pt}}R$ for some
$R\in\mathcal N_{\mathrm g}\cup\mathcal N_{\mathrm i}^{\mathrm{pt}}$, and no
guarded reducible normal form is $\sim_{\mathrm{pt}}$-equivalent to any member
of $\mathcal N_{\mathrm i}^{\mathrm{pt}}$.
\end{enumerate}
\end{theorem}

Writing $\mathcal M_{\mathrm{good}}$ for the set of good rules over~$\K$ and
$\mathcal R_{\mathrm i}$ for the restriction of~$\mathcal R$ to
$\mathcal N_{\mathrm i}$, Theorems~\ref{thm:irr-class}, \ref{thm:sep},
and~\ref{thm:o2-pt-complete} assemble into the commutative quotient tower
\[
\begin{tikzcd}[column sep=2.8em, row sep=2.1em]
 \mathcal M_{\mathrm{good}} \arrow[r, two heads] \arrow[dr, two heads] &
 \mathcal M_{\mathrm{good}}/\!\declsim \arrow[r, "\sim"] \arrow[d, two heads] &
 \mathcal N_{\mathrm i}/\mathcal R_{\mathrm i} \arrow[d, two heads, "\text{Thm.~\ref{thm:pt-merge}}"] \\
 &
 \mathcal M_{\mathrm{good}}/\!\sim_{\mathrm{pt}} \arrow[r, "\sim"'] &
 \mathcal N_{\mathrm i}^{\mathrm{pt}}/\mathcal R_{\mathrm i}^{\mathrm{pt}}
\end{tikzcd}
\]
linking the fine declared classification to the coarse autonomous
point-transformation quotient.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\caption{The seven minimal irreducible classes $\mathcal N_{\mathrm i}^{\mathrm{pt}}$
under the autonomous point-transformation relation $\sim_{\mathrm{pt}}$
(Theorem~\ref{thm:o2-pt-complete}). Here $D(p,q,r)$ is the affine discriminant
of Theorem~\ref{thm:pt-merge}.}
\label{tab:o2-pt-classes}
\begin{tabular}{@{}L{2.05cm}L{1.75cm}L{3.15cm}L{3.65cm}L{4.45cm}@{}}
\toprule
Family & Normal form & Validity & Exact $\sim_{\mathrm{pt}}$ modulus ($\mathcal R_{\mathrm i}^{\mathrm{pt}}$) & Collapsed $\declsim$ strata\\
\midrule
Homogeneous affine & $A(1,p,q,r,0)$ & $p,q,r\ne0$ & $(p',q',r')=\mu(p,q,r)$ or $\mu(r,q,p)$ ($\mu\ne0$) & Homog.\ affine $+$ simple-root ess.\ affine ($D\ne0$)\\
\addlinespace[2pt]
Resonant ess.\ affine & $A(1,p,q,r,1)$ & $p,q,r\ne0$, $(1+p)(1+q)(1+r)=0$, $D=0$ & $(p',q',r')=(p,q,r)$ or $(r,q,p)$ & Double/triple-root ess.\ affine (no homog.\ rep.)\\
\addlinespace[2pt]
Miwa (discrete BKP) & $M_{1,r}$ & $r\ne0$ & $r'=r$ (completely rigid) & Miwa family $M_{1,r}$ (weight-$3$ diag.\ stab.)\\
\addlinespace[2pt]
Edge quadric & $E(1,1,0)$ & always & unique point class & All $E(1,r,0)$ and exceptional $E(1,-1,1)$\\
\addlinespace[2pt]
Rigid binomials & $B_A(1)$ & $A\in\{\{1,4,5,7\},$ $\{2,4,6,7\},\{3,5,6,7\}\}$ & $A'\in\{A,\rho(A)\}$ ($2$ classes: $\{1457,3567\}$ and $\{2467\}$) & Rigid $B_{1457},B_{3567},B_{2467}$ ($\forall\kappa\ne0$) \emph{and} $\{0167,0347\}(\pm1)\to B_{1457}(1)$, $\{0257\}(\pm1)\to B_{2467}(1)$\\
\addlinespace[2pt]
Weight-$6$ binomials & $B_A(\kappa)$ & $A\in\{\{0,1,6,7\},\{0,2,5,7\},$ $\{0,3,4,7\},\{1,2,3,7\}\}$, $\kappa\ne0$; $A\ne\{1,2,3,7\}\Rightarrow\kappa^2\ne1$ & $A'\in\{A,\rho(A)\}$ and ($\kappa'=\kappa\vee\kappa'\kappa=1\vee(A=\{1,2,3,7\}\wedge\kappa^2=\kappa'^2=1)$) & Weight-$6$ binomials away from $\pm1$, plus isolated $B_{1237}(\pm1)$ (absorbing $\prod X_v-\kappa$)\\
\addlinespace[2pt]
Schwarzian BKP & $\mathrm{sBKP}$ & always & unique point class & All level twists $\mathrm{sBKP}^\gamma$ (including torus twists and lattice translates)\\
\bottomrule
\end{tabular}
\end{table}

Three sharp phenomena emerge from Theorem~\ref{thm:o2-pt-complete}:
(i)~all level twists $\mathrm{sBKP}^\gamma$ collapse to the single isolated
point class $\mathrm{sBKP}$;
(ii)~the weight-six binomial fibers at $\kappa=\pm1$ bifurcate, with the
rigid-binomial torus absorbing $\{0167,0347\}(\pm1)\to B_{1457}(1)$ and
$\{0257\}(\pm1)\to B_{2467}(1)$ while $B_{1237}(\pm1)$ (absorbing
$\prod X_v-\kappa$) stays isolated; and
(iii)~the double/triple-root essential affine locus $D=0$ is the unique
irreducible full-support class with no homogeneous
$\sim_{\mathrm{pt}}$-representative. Internal separation within the guarded
point quotient remains open (Problem~\ref{pb:extensions}).

\subsection{Global lattice solutions across the classification}\label{sec:solutions}
\begin{definition}[Global lattice solutions and solution regimes]\label{def:sol-lin}
Let $P\in\K[X_0,\dots,X_7]$ be a multiaffine cube rule.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item A \emph{global $\mathbb Z^3$-solution} of $P$ is a lattice field
$u:\mathbb Z^3\to\K$ such that $P$ vanishes on every elementary cube
$(i,j,k)+\{0,1\}^3$ in the slot ordering of Section~\ref{sec:setting}:
\[
 P\bigl(u_{i,j,k},\,u_{i+1,j,k},\,u_{i,j+1,k},\,u_{i,j,k+1},\,
        u_{i+1,j+1,k},\,u_{i+1,j,k+1},\,u_{i,j+1,k+1},\,u_{i+1,j+1,k+1}\bigr)=0
\]
for all $(i,j,k)\in\mathbb Z^3$ (where $u_{i,j,k}=u(i,j,k)$). Analogously, a
\emph{global $\mathbb Z^4$-solution} is a field $U:\mathbb Z^4\to\K$ satisfying
$P=0$ on every elementary three-cube across all four coordinate face-families
of $\mathbb Z^4$ in increasing direction order.
\item In Theorem~\ref{thm:sol-dichotomy}, we partition the irreducible normal
forms $\mathcal N_{\mathrm i}$ operationally into two structural regimes:
the \emph{explicitly linearizable} families, for which Theorem~\ref{thm:sol-lin}
establishes an exact \emph{if-and-only-if} general-solution parametrization
on $\mathbb Z^3$ (on the stated regular or nonvanishing domains) by arbitrary
lower-dimensional boundary functions via linear difference operators, Darboux
edge potentials, or multiplicative/abelian-group recurrences; and the
\emph{classical soliton} families $M_{1,r}$ and $\mathrm{sBKP}^\gamma$, for
which Theorem~\ref{thm:sol-int} constructs explicit soliton, Pfaffian,
Laurent, $\tau$-ratio, and four-dimensional auto-B\"acklund families.
We do not claim a complete parametrization of all global solutions of
$M_{1,r}$ or $\mathrm{sBKP}^\gamma$, nor a formal impossibility proof ruling
out all linearizing transformations for those two families.
\end{enumerate}
\end{definition}

Global lattice solutions are standard in discrete integrable
systems~\cite{BobenkoSuris2008,HJN2016}; the explicit partition in~(ii)
mirrors the two-dimensional linearizability
perspective~\cite{LeviScimiterna2011} across $\mathcal N_{\mathrm i}$. Common
M\"obius pullbacks (away from poles), lattice translations, nonzero scalars,
and $\rho$ transport global solutions bijectively. Analyzing the solution
structures of every family in $\mathcal N$ yields the following summary
(Figure~\ref{fig:solution-dichotomy}).

\begin{theorem}[Solution-regime partition and universal global solvability]\label{thm:sol-dichotomy}
Let $\K$ be a field and consider $\mathcal N=\mathcal N_{\mathrm g}\cup\mathcal N_{\mathrm i}$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Structural partition on $\mathcal N_{\mathrm i}$:} under the
operational partition of Definition~\ref{def:sol-lin}(ii), the two classical
soliton families are precisely the Miwa rules $M_{1,r}$ ($r\ne0$) and the
Schwarzian BKP level twists $\mathrm{sBKP}^\gamma$ ($\det\gamma\ne0$).
The remaining five irreducible families are explicitly linearizable, with exact
necessary-and-sufficient general-solution formulas on $\mathbb Z^3$ on the
regular or nonvanishing domains specified in Theorem~\ref{thm:sol-lin}.
\item \textbf{Universal coverage of $\mathcal N$:} over any algebraically
closed field of characteristic zero, every rule in $\mathcal N_{\mathrm g}$
inherits $0\mathrm{D}$, $1\mathrm{D}$, or $2\mathrm{D}$ kernel-foliated global
$\mathbb Z^3$-solutions (from its vertex, M\"obius top-edge, or principal
$2$-face kernel), and every rule in $\mathcal N_{\mathrm i}$ admits an explicit
global $\mathbb Z^3$-solution.
\end{enumerate}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.73, transform shape, >=Latex]
 \node[box,minimum width=16.0cm,minimum height=0.82cm,align=center] (top) at (8.15,8.40)
   {\textbf{Unconditional Normal-Form List:}\; $\mathcal N=\mathcal N_{\mathrm g}\cup\mathcal N_{\mathrm i}$\\[1pt]
    (Theorems~\ref{thm:main-uncond} and~\ref{thm:sol-dichotomy})};

 \node[box,text width=3.35cm,minimum height=1.38cm,align=center] (ghdr) at (1.85,6.65)
   {\textbf{Guarded Sector}\\$\mathcal N_{\mathrm g}$ (reducible /\\non-full-support)};
 \node[leaf,text width=3.35cm,minimum height=5.06cm,align=center] (gbody) at (1.85,2.73)
   {\textbf{Kernel Foliations}\\[5pt]
    $\bullet$ Vertex $U_7$: $0\mathrm{D}$ constant\\[3pt]
    $\bullet$ M\"obius edge $U_e$: $1\mathrm{D}$\\[3pt]
    $\bullet$ $2$-face $U_u$: $2\mathrm{D}$ quad slices\\
    (incl.\ pairings \& cubic $1/u$)\\[6pt]
    \emph{Slice-by-slice reduction}\\
    (Section~\ref{sec:solutions})};

 \node[box,text width=5.3cm,minimum height=1.38cm,align=center] (lhdr) at (7.05,6.65)
   {\textbf{Explicitly Linearizable}\\($5$ families); exact \emph{iff}\\general solutions on regular domains};
 \node[leaf,text width=5.15cm,minimum height=1.30cm,align=center] (laff) at (7.05,4.45)
   {\textbf{1--2. Affine} $A(1,p,q,r,0)$ \& resonant $A(1,p,q,r,1)$\\
    d'Alembert factorization $+$ secular drift (deg $1$--$3$)};
 \node[leaf,text width=5.15cm,minimum height=1.30cm,align=center] (ledge) at (7.05,2.73)
   {\textbf{3--4. Edge quadrics} $E(1,r,0)$ \& $E(1,-1,1)$\\
    Darboux edge potential $w=(a+bT_2)u+c$, $j$-integration};
 \node[leaf,text width=5.15cm,minimum height=1.30cm,align=center] (lbin) at (7.05,1.01)
   {\textbf{5. Seven binomials} $B_A(\kappa)$ \& $\prod X_v-\kappa$\\
    Log-linearization, abelian-group \& tropical lift};
 \draw[dashed,rounded corners=3pt,black!55] (4.18,0.20) rectangle (9.92,5.26);

 \node[finalbox,text width=5.5cm,minimum height=1.38cm,align=center] (ihdr) at (13.35,6.65)
   {\textbf{Classical Soliton Families ($2$)}\\Explicit solitons, Pfaffians\\\& auto-B\"acklund pairs};
 \node[leaf,fill=gray!8,text width=5.5cm,minimum height=1.78cm,align=center] (imiwa) at (13.35,4.37)
   {\textbf{6. Miwa / discrete BKP} $M_{1,r}$\\
    $3\mathrm{D}/4\mathrm{D}$ $1$- \& $2$-solitons; $(2n+4)$ Pfaffians\\
    (Cartan pure spinors); Carroll--Speyer\\
    positive cube ($I^{ij+jk-ik}$) \& $2$-step Laurent};
 \node[leaf,fill=gray!8,text width=5.5cm,minimum height=1.78cm,align=center] (isbkp) at (13.35,1.09)
   {\textbf{7. Schwarzian BKP twists} $\mathrm{sBKP}^\gamma$\\
    Inscribed-tetrahedron cross-ratios; $\mathrm{PGL}_2^2$;\\
    $\mathrm{GL}_2$ $\sqrt{\gamma}$ transport; $3\mathrm{D}/4\mathrm{D}$ solitons;\\
    $4\mathrm{D}$ auto-B\"acklund (inversive cube nets)};

 \draw[->,thick] (top.south -| ghdr.north) -- (ghdr.north);
 \draw[->,thick] (top.south -| lhdr.north) -- (lhdr.north);
 \draw[->,thick] (top.south -| ihdr.north) -- (ihdr.north);
 \draw[->,thick] (ghdr.south) -- (gbody.north);
 \draw[->,thick] (lhdr.south) -- (7.05,5.26);
 \draw[->,thick] (ihdr.south) -- (imiwa.north);
 \draw[->,very thick] (imiwa.south) -- (isbkp.north);
 \node[fill=white,inner sep=2pt,font=\scriptsize\itshape] at (13.35,2.73)
   {$4\mathrm{D}$ BKP $\tau$-ratio $\varphi=\tau(\cdot,1)/\tau(\cdot,0)$};
\end{tikzpicture}
\caption{Solution structures across $\mathcal N$
(Theorems~\ref{thm:sol-dichotomy}--\ref{thm:sol-int}). Five irreducible
families admit exact \emph{if-and-only-if} general-solution parametrizations on
their stated regular or nonvanishing domains in $\mathbb Z^3$
(Theorem~\ref{thm:sol-lin}); the two classical soliton families
$M_{1,r}$ and $\mathrm{sBKP}^\gamma$ carry explicit soliton, Pfaffian, and
auto-B\"acklund families linked by the $4\mathrm{D}$ BKP $\tau$-ratio bridge
(Theorem~\ref{thm:sol-int}); and guarded rules inherit $0\mathrm{D}$,
$1\mathrm{D}$, or $2\mathrm{D}$ kernel foliations.}
\label{fig:solution-dichotomy}
\end{figure}

We summarize the exact general-solution theorems for the five linearizable
families, the explicit soliton and Pfaffian constructions for the two soliton
families, and the kernel foliations on the guarded sector (writing
$T_1,T_2,T_3$ for unit lattice shifts along $i,j,k$).

\begin{theorem}[Explicit general solutions of the linearizable families]\label{thm:sol-lin}
Let $\K$ be any field.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Rank-one affine forms ($p,q,r\in\K^\times$):}
$u:\mathbb Z^3\to\K$ solves $A(1,p,q,r,0)=(1+pT_1)(1+qT_2)(1+rT_3)u$ iff
$u(i,j,k)=(-p)^{-i}f_1(j,k)+(-q)^{-j}f_2(i,k)+(-r)^{-k}f_3(i,j)$ for
$f_m:\mathbb Z^2\to\K$. When $(1+p)(1+q)(1+r)=0$, $A(1,p,q,r,1)$ has no
constant solution, and its general solution is $u_p+u_{\mathrm{hom}}$ with
secular drift $u_p=i/((1+q)(1+r))$ ($p=-1$, mult.~$1$), $-ij/(1+r)$
($p=q=-1$, mult.~$2$), or $ijk$ ($p=q=r=-1$, mult.~$3$), and permutations;
isotropic rules lift identically to $\mathbb Z^4$.
\item \textbf{Edge quadrics ($a,b\in\K^\times$, $c\in\K$):}
with edge potential $w=au+bT_2u+c$, a field $u:\mathbb Z^3\to\K$ with $w$
nowhere vanishing solves $E(a,b,c)$ iff $w(i,j,k)=\alpha(i,j)\beta(j,k)$ for
$\alpha,\beta:\mathbb Z^2\to\K^\times$, which recovers $u$ uniquely from any
initial slice $u_0(i,k)=u(i,0,k)$ by bidirectional first-order recurrence in
$j$. This characterizes $E(1,r,0)$ and $E(1,-1,1)$ (which also carries the
zero-potential drift $u=j+\varphi(i,k)$).
\item \textbf{Seven binomials, product rule, and tropical lift ($\kappa\in\K^\times$, $u:\mathbb Z^3\to\K^\times$):}
$u$ solves $B_{1237}(\kappa)$ iff $u=\kappa^{ijk}\alpha(i,j)\beta(i,k)\gamma(j,k)$,
and solves $\prod_v X_v-\kappa$ iff $u=\chi_\kappa\cdot\mathrm{PI}(v)$
($\chi_\kappa=\kappa$ on $(2\mathbb Z)^3$ and $1$ elsewhere,
$\mathrm{PI}(v)=v^{(-1)^{i+j+k}}$) for a nonvanishing solution $v$ of
$B_{1237}(1)$. For $B_{0167}(\kappa)$ (and symmetrically $B_{0257},B_{0347}$),
the edge product $u\cdot T_1u=\kappa^{jk}\alpha(i,j)\beta(i,k)$ integrates
alternatingly in~$i$; for $B_{1457}(\kappa)$ (and $B_{2467},B_{3567}$), the
plaquette product satisfies $T_1Q_1=\kappa Q_1$, giving
$u=\gamma(j,k)\kappa^{i\cdot\mathbf 1_{2\mid j,k}}(A(i,j)B(i,k))^{(-1)^{j+k}}$.
Any group homomorphism $(G,+)\to(\K^\times,\cdot)$ lifts additive solutions to
binomial solutions, realizing both the tropical/ultradiscrete
limit~\cite{TTMS1996} and elliptic-group solutions.
\end{enumerate}
\end{theorem}

The remaining two irreducible families are the classical soliton systems
of the classification: Miwa/discrete BKP~\cite{Miwa1982,DJM1983,BobenkoSuris2008,HJN2016}
connects Moutard superposition and direct linearizing
transforms~\cite{NimmoSchief1997,FuNijhoff2017}, Cartan pure spinors and
B-quadrilateral geometry~\cite{HirotaOhta1991,GNT2001,Doliwa2007}, and the
Laurent cube recurrence~\cite{FZ2002,CarrollSpeyer2004,HenriquesSpeyer2010},
while Schwarzian BKP~\cite{KS2002,Schief2003,KingSchief2003} governs inversive
Menelaus/Clifford cube nets and links to $M_{1,-1}$ by a $4\mathrm{D}$
$\tau$-ratio bridge.

\begin{theorem}[Explicit solutions of Miwa / discrete BKP and Schwarzian BKP]\label{thm:sol-int}
Let $\K$ be a field.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt]
\item \textbf{Miwa $M_{1,r}$:} quadratic gauge $u=s^{ij+ik+jk}\tau$ ($s\ne0$)
maps $M_{1,-s^2}$ bijectively to $M_{1,-1}$, which carries explicit
$3\mathrm{D}/4\mathrm{D}$ vacuum, $1$- and $2$-soliton, and linear rational
solutions, arbitrary-order bordered Pfaffian solutions $\operatorname{Pf}(v),\dots,\operatorname{Pf}(a,b,c,d,v)$,
and (when $I^2=-1$) a $3\mathrm{D}$ bijection $u=I^{ij+jk-ik}f$ with the
all-positive cube recurrence $X_0X_7=X_1X_6+X_2X_5+X_3X_4$ (whose two-step
evolution cancels its non-monomial denominator into a positive Laurent
polynomial, while the unique minus sign on $(1,3)$ explains why the positive
cube fails autonomous $4\mathrm{D}$ consistency in Remark~\ref{rem:controls}).
\item \textbf{Schwarzian BKP $\mathrm{sBKP}^\gamma$:} away from poles,
$\mathrm{sBKP}=0$ is equality of inscribed-tetrahedron cross-ratios
(invariant under independent $\mathrm{PGL}_2\times\mathrm{PGL}_2$ maps on the
even/odd sublattices). For $\gamma=M^2$ ($M\in\mathrm{GL}_2(\K)$, automatic
over algebraically closed characteristic-zero $\K$),
$f=M^{-(i+j+k)}\cdot u$ transports solutions bijectively between
$\mathrm{sBKP}^\gamma$ and $\mathrm{sBKP}$ in $3\mathrm{D}$ and $4\mathrm{D}$.
Every nonvanishing $4\mathrm{D}$ solution $\tau$ of $M_{1,-1}$ descends via
$\varphi=\tau(\cdot,1)/\tau(\cdot,0)$ to a $3\mathrm{D}$ solution of
$\mathrm{sBKP}$ (and $5\mathrm{D}$ $\tau$-functions to $4\mathrm{D}$ solutions),
yielding explicit $3\mathrm{D}/4\mathrm{D}$ solitons and global $4\mathrm{D}$
auto-B\"acklund pairs (with a pole-free $\Q$-witness) for every
$\mathrm{sBKP}^{M^2}$.
\end{enumerate}
\end{theorem}

Every guarded rule $P=A\cdot R\in\mathcal N_{\mathrm g}$ inherits the slice
foliations of its kernel $R$ ($0\mathrm{D}$ constants for vertex kernels,
$1\mathrm{D}$ M\"obius recurrences for top-edge kernels, and $2\mathrm{D}$
quad-slice solutions for principal $2$-face kernels—including explicit
multiplicative/periodic waves for homogeneous face pairings and reciprocal
linear waves for homogeneous cubic faces—alongside degenerate solutions with
$A=0$). As in two-dimensional consistency around the
cube~\cite{LeviScimiterna2011}, $4\mathrm{D}$ consistency captures a large
explicitly linearizable and foliated sector alongside the classical soliton
core of Miwa/discrete BKP and Schwarzian BKP. This bilinear-to-Schwarzian
architecture complements recent work on symmetric and elliptic-coefficient BKP
systems~\cite{LNSZ2021,ShiFeng2026} and bilinear B\"acklund--Darboux
transformations~\cite{Zabrodin2026}.

\section{Open questions}\label{sec:open}

\begin{problem}[A shorter direct geometric proof]\label{pb:global}
Derive the parity, edge-pair, or antipodal rank bound $\Tri(P)$ directly from
consistency on every irreducible full-support rule, without resorting to the
four-regime jet and singular-level case splits.
\end{problem}
Theorem~\ref{thm:regular-face} settles the regular face stratum carrying
Schwarzian BKP, and Section~\ref{sec:conjS2} already replaces the order-two
level analysis inside the main proof by direct rank-two closure over any
infinite field; exceptional face factors, singular edges, and first-order level
vanishing remain open for a unified direct route.

\begin{problem}[Parametric, non-autonomous, and arithmetic extensions]\label{pb:extensions}
Extend the classification to parameter-dependent and non-autonomous eight-face
cube systems (the three-dimensional analogue of Boll's asymmetric quad
systems~\cite{Boll2011,Boll2012}), non-closed fields, and positive
characteristic, and determine internal separation of the guarded sector under
$\sim_{\mathrm{pt}}$.
\end{problem}
Non-autonomous eight-face systems include mixed-family cubes and faces that are
not individually autonomously consistent, while non-closed fields and positive
characteristic raise descent questions and characteristic-dependent exceptional
strata.

\begin{problem}[Higher-dimensional resonances and dimensional rigidity]\label{pb:jet-resonance}
For ordered $d$-cube rules ($d\ge4$) around a regular constant solution on the
Segre torus (Theorem~\ref{thm:segre-general}), characterize the resonance loci
where $\dim T_n(L)$ exceeds its generic gauge value: are they finite unions of
torsion cosets controlled by repeated root-of-unity multipliers, and do the
only consistent rules on the Segre torus consist of common M\"obius images of
linear rules and, at sign characters $\chi$, the binomial deformations with
cubic jet $e_3(\chi X)$ (Proposition~\ref{prop:cubic-dir})?
\end{problem}
Compare Tsarev and Wolf's result that Cayley's $2\times2\times2$
hyperdeterminant is $4\mathrm{D}$-consistent whereas the
$2\times2\times2\times2$ hyperdeterminant fails $5\mathrm{D}$
consistency~\cite{TW2009}; it likewise remains open whether every $d\ge4$
admits a finite list of vertex groupings on one of which every irreducible
full-support consistent rule has flattening rank at most two.

\end{document}